\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{array,booktabs,xcolor}
\definecolor{ink}{RGB}{14,52,81}
\definecolor{sea}{RGB}{0,90,88}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Dr Raj Kadiwar},pdfsubject={A categorical approach to shtukas over Spec ℤ. Version 1, 2 January 2027.},pdfkeywords={Arithmetic geometry, integral cohomology, syntomic gauges, shtukas},bookmarksnumbered=true,pdftitle={An integral diagram of arithmetic realizations}]{hyperref}
\definecolor{soft}{RGB}{74,92,101}
\allowdisplaybreaks[1]
\hypersetup{bookmarksopen=false}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{\mathbf G}
\newcommand{\A}{\mathbf A}
\newcommand{\Pj}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\frX}{\mathfrak X}

\newcommand{\Et}{\mathrm{\acute et}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{crys}}
\newcommand{\syn}{\mathrm{Syn}}
\newcommand{\prism}{\Delta}

\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}

\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\unit}{\mathbf 1}
\newcommand{\SL}{\mathcal S}
\newcommand{\hL}{\widehat\otimes^{\mathbf L}}
\newcommand{\Lt}{\otimes^{\mathbf L}}
\newcommand{\RG}{R\Gamma}
\newcommand{\invlim}{\operatorname*{lim}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\ra}{\longrightarrow}
\newcommand{\iso}{\xrightarrow{\ \sim\ }}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-30pt}
{\small\color{sea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 2 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{ink}An integral diagram of arithmetic realizations\par}
\vspace{4pt}
{\large\color{ink} A categorical approach to shtukas over $\Spec\Z$\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}
For a smooth proper scheme over an integer open we give a single diagram of integral cohomology complexes. The base is a sheaf of stable categories on two axes of places. Its finite diagonal carries perfect syntomic gauges, and a graded construction makes their integral one-leg modifications and de Rham markings explicit. We check the comparisons on maps by following the direct image evaluations. Arithmetic descent gives a uniqueness theorem for lifts of the graded period marking. For finite covers we compute the kernel on degree-two maps of projection to all individual charts. In the colimit over geometric opens this kernel has dimension zero or the cardinality of the continuum over the rationals according to the ordinary units. On a fixed open we give an order three example. We also construct an order thirteen arrow between finite-cover objects which admits every finite depth of division over the generic point but no compatible infinite sequence. We compute the density of primes whose removal allows each depth. We compare the scope with a public rational representation predicate, without identifying either object with an announced candidate.
\end{abstract}

\noindent\textcolor{sea}{\small\bfseries Reading guide.}\enspace
{\small Theorem~\ref{main} states the proposed construction. For a concrete test of gluing, see Example~\ref{ghost} on p.~\pageref{ghost}. Section~\ref{public} compares the scope with a public Lean statement. The arguments are presented for expert scrutiny.}

\section{The question and the results}
Scholze's discussion of shtukas for $\Spec\Z$ \cite[\S9]{Rio} suggests seeking a single object whose different restrictions account for cohomology at different places. There is a concrete difficulty even at one prime. A de Rham lattice, a Frobenius object after inverting a divisor and an \'etale representation do not specify the integral map across that divisor. At another level, a list of comparison isomorphisms on individual varieties need not specify a functor on maps between them.

The present question concerns the cohomological realizations in that picture. In particular, it leaves open the construction of absolute differentials and an arithmetic Kodaira--Spencer class discussed in \cite[\S1.2]{JT}. We use a categorical interpretation of the base. Call the following the arithmetic realization problem. It is a proposed precise test of one part of that programme, independent of any attribution in Section~\ref{public}. An integer open means $S_N=\Spec\Z[1/N]$ for a positive integer $N$. The construction must apply at once to every such open and all smooth proper schemes over it. In particular good primes include every prime not dividing $N$. Shrinking the geometric open must leave the other axis independently available.

\begin{theorem}\label{main}
There is a sheaf of ringed coefficient categories on the rectangles of Section~\ref{site}, with perfect and vector objects and a specified finite diagonal, and a contravariant functor
\[
 X\longmapsto C(X)\in\SL(S_N)
\]
on all smooth proper $X/S_N$. It is compatible with every restriction $S_M\to S_N$. Its realizations have the following properties.
\begin{enumerate}
\item At each prime $\ell$ the column is the derived integral \'etale system off $\ell$, with geometric Frobenius at every good $p\ne\ell$. At each good $p$ the diagonal recovers the crystalline complex over the actual residue field with Frobenius. It gives the integral modification at the untilt leg, with the \'etale comparison of Section~\ref{gauge} and the de Rham marking of Sections~\ref{legs}--\ref{degrees}. In the vector range specified in Section~\ref{degrees} one obtains a one-leg shtuka and the identification of the second period lattice with the scalar extension of the integral \'etale stalk, with Galois descent.
\item The filtered value is algebraic de Rham cohomology with its Hodge filtration. The infinite geometric value is integral singular cohomology with its real action, with the semilinear comparison after extension to $\C$. Its lattice in cohomology is the quotient by torsion.
\item All comparisons are natural and coherent on the overlaps. The perfect complexes retain torsion. They give finite projective degrees wherever formation of cohomology is locally free with base change, with the precise tests of Proposition~\ref{split}.
\end{enumerate}
\end{theorem}

Sections~\ref{site}--\ref{degrees} give the proof and specify its imports. Section~\ref{examples} computes the unit, $H^2$ of the projective line and $H^1$ of $y^2=x^3-x$ over $\Z[1/2]$, including ordinary and supersingular primes and changes of basis on the leg. Only the direct image of the unit to the arithmetic base is needed. No theorem about arbitrary relative coefficients or an additional positive period edge at a deleted geometric prime is assumed.

Theorem~\ref{rigidity} gives the uniqueness of a marked graded lift over the arithmetic period site, including higher maps. Theorems~\ref{detect} and \ref{retainedtheorem} compute the primary torsion in degree two between finite-cover objects before and after deletion of the geometric point at the coefficient prime, with its column retained. Example~\ref{ghost} gives a nonzero class for $\Q(\sqrt{-23})$ visible only in the compatibility paths. Theorem~\ref{allkernel} relates this failure of joint faithfulness to local logarithms and class groups. In the generic group Proposition~\ref{maximal} identifies the missing maps with its largest divisible subgroup, even when one tests only the completed field columns. Theorem~\ref{pell} reads a coherent division obstruction in the mapping group of the global category, with finite diagrams for all the individual divisions. In particular an arrow can vanish after each finite reduction over the generic point while remaining visible in a completed coefficient column. Section~\ref{public} gives explicit rationally identical inputs whose integral reductions at two and three differ.

These results have limited scope. Our substitute for the product carries its coefficients by a graph of actual restrictions. It does not construct a scheme over a field with one element, a real Weil theory of finite-field fibres as envisaged in \cite[Conj.~9.5]{Rio}, or an intrinsic characterization of the geometric image. The arithmetic realization problem and its three prescribed tests are research criteria. They are not claimed to be axioms supplied by Alp\"oge. No consequence for the other problems in his announcement is inferred.

\section{The base and its sections}\label{site}
Let $S=S_N=\Spec\Z[1/N]$ with $N\geq 1$. Enlarge the set of points of $S$ by one point $\infty$. Its nonempty opens contain the generic point and omit at most finitely many of the remaining points. Make the same construction for $\Spec\Z$. Our site consists of rectangles $U\times V$ in the ordinary topological product of these two spaces, with union covers. Include the empty rectangle. Write $U_f,V_f$ for the finite scheme opens obtained by deleting $\infty$. Put
\[
 S_0=U_f\cap V_f,\quad R=\Gamma(S_0,\OO),\qquad R_V=\Gamma(V_f,\OO).
\]
Only $S_0$ uses the ordinary scheme intersection inside $\Spec\Z$. The two axes can be shrunk independently. The ringed structure of our substitute for a product is the following diagram of coefficient categories, defined before choosing any variety.

\subsection{Charts}
Use stable infinity categories. Limits, mapping spectra, tensor products, completions, fixed points and descent data are derived unless qualified. A graded module uses internal weights, independent of cohomological degree. Use a variable $t$ of weight $-1$, so the weight $r$ term of a Rees complex is the decreasing step $\Fil^r$. A lisse tower means a compatible system of locally perfect locally constant complexes for the rings $\Lambda_{\ell,n}=\Z/\ell^n$ with derived transition to the smaller ring. At a fixed prime on a quasi-compact base use finite Tor amplitude with bounds independent of $n$. Such bounds can be checked at level one by minimal complexes at stalks. Equivariance means homotopy coherent action and perfection is tested on forgetting the action, also at two.

On a nonempty rectangle take the following vertices.
\begin{enumerate}
\item A graded perfect complex $D$ over $R[t]$.
\item For every prime $\ell\in V_f$, a lisse tower $K_\ell$ on $U_f[1/\ell]_{\Et}$.
\item For every prime $p\in S_0$, a perfect complex $E_p$ on $Y_p^{\syn}$, where $Y_p=\Spf\Z_p$. This is the syntomic stack, obtained from the Nygaard stack by identifying its two prismatic opens, with the conventions of \cite{GM,Pent}. Such perfect complexes are perfect $F$-gauges.
\item If $\infty\in U$, a perfect $R_V$-complex $B$ with linear action of $C_2=\Gal(\C/\R)$.
\end{enumerate}
On the empty rectangle use the zero category. Each of the following edges requires a specified equivalence of the images in the indicated category.
\begin{itemize}
\item At a retained diagonal $p$ compare the completed graded $D$ and the Hodge-filtered de Rham pullback of $E_p$ on $Y_p^{\dR,+}$, the completed graded line $[\widehat{\A}^1_-/\G_m]$ over $\Z_p$ (completion at $p$). Compare $K_p|_{\Q_p}$ and $T_{\Et} E_p$ on $Y_{p,\eta}=\operatorname{Spa}(\Q_p,\Z_p)$. The latter functor is the open transition of Section~\ref{legs} on the prismatic restriction, followed by Laurent extension and the equivalence for Laurent $F$-crystals of \cite[Cor.~3.7]{BSF}. Use derived lisse $\Z_p$-complexes there. The former pullback uses the generic point and analytification at every finite level.
\item If $\infty\in U$, match $B\Lt\Lambda_{\ell,n}$ with the complex at $\Spec\C$ of $K_{\ell,n}$, compatibly in $n$ and equivariantly for conjugation. The real action comes from the field extension, with trivial action on the coefficient ring.
\item At $(\infty,\infty)$ compare $D|_{t=1}\Lt\C$ and $B\Lt\C$ with semilinear conjugation. On the first side conjugate the scalars. On the second also act on $B$.
\end{itemize}
For the analytic point take the derived complete lisse category of \cite[Notation~3.1, Ex.~3.5 and Cor.~3.7]{BSF} on the pro-\'etale site of the associated diamond. We use the quasi-pro-\'etale notation for this site when distinguishing it from the older adic convention. The restriction of the column is the derived inverse limit of the pulled-back finite levels. In Section~\ref{gauge} we check the finite-level comparison and the passage to this limit. This construction keeps the transition homotopies.

\begin{definition}
$\SL(U,V)$ is the limit of this graph, with two arrows into each edge category. Write $\SL(S)$ for the full rectangle with both infinite points. A map consists of vertex maps with paths between the composites on the edges. In particular its mapping spectrum is the fibre of the difference of the two edge restrictions from the product of vertex mapping spectra to the product of edge mapping spectra, using the given equivalences. A map is invertible precisely when every vertex map is. Vector objects have vector bundles at the ringed vertices, finite locally free lisse sheaves at the finite levels and finite projective Betti module, all in degree zero.
\end{definition}

\begin{proposition}\label{descent}
These categories form a sheaf of rigid symmetric monoidal stable categories for rectangle covers. Restriction localizes $R$ and $R_V$, pulls back on finite slices, and discards exactly the missing point entries and comparisons.
\end{proposition}
\begin{proof}
Pull a cover back along the finite diagonal for $D$, along the geometric slice at fixed coefficient $\ell$ for $K_\ell$, and along the coefficient slice at geometric infinity for $B$. These are ordinary open covers. Apply Zariski descent for graded perfect complexes, \'etale sheaves with the stated local conditions and ordinary perfect complexes respectively. Taking towers and actions commutes with limits. At a fixed prime the amplitude bound follows on a finite subcover. For each gauge or edge the support is a single pair, whose nonempty induced covers contain the identity. All tests commute with intersections. Taking products and the graph limit proves descent. All restrictions are exact symmetric monoidal. The duals glue because the transition maps are invertible. No bound on Tor amplitude uniform over different coefficient primes is used.
\end{proof}

Thus deleting a geometric prime $p$ can leave its entire generic coefficient column. Deleting a coefficient prime has a different effect. The finite Frobenius maps below belong to the individual columns, gauge charts and their specified overlaps. Iteration within a chart uses successive Frobenius pullbacks and removal of the corresponding translated divisors. There are no global Frobenius lifts of $\Z$ in the construction and no imposed square between distinct primes. At the infinite coefficient place we specify the complex comparison only where both infinite points are present. No twistor bundle or real realization of a positive characteristic fibre is asserted.

\section{Cohomology and the classical edges}\label{classical}
Let $f:X\to S$ be smooth proper. Empty input gives the zero object. Allow disconnected input and put $d$ equal to the largest relative dimension otherwise. On the full rectangle take
\begin{align}
 D_X&=\RG(X,\mathcal R_H\Omega^\bullet_{X/S}),&
 B_X&=\RG_{\rm sing}(X(\C),\Z),\label{formula}\\
 K_{X,\ell,n}&=R(f_{S[1/\ell]})_*\Lambda_{\ell,n},&
 E_{X,p}&=R(g^{\syn})_*\OO,\quad
 g:\frX_p=\widehat X_p\to Y_p .\nonumber
\end{align}
Here $p\nmid N$ in the fourth entry, with \emph{no} such constraint on $\ell$ in the third. All arrows into a given overlap will come from the evaluation maps $f^*Rf_*\unit\to\unit$ in the pertinent theories. We first explain the classical ones.

\subsection{A filtered complex}
The Rees term in cohomological degree $j$ is $\Omega^j[t]$ generated in weight $j$, with differential $t\,d_{\dR}$. Thus the weight $r$ complex is $\Omega^{\ge r}$, with the original degrees. The differential is linear over the base, generally not over the functions upstairs. Perfection and arbitrary derived change of base of every step follow by the finite filtration and proper flat coherent base change on each locally free term \cite[Tag 0FM0]{Stacks}. For the Rees assertion, filter by form degree. Each successive quotient of the pushforward is an ordinary perfect complex tensored with $R[t]$ and shifted in weight and cohomological degree. In particular $t=0$ gives the direct sum of the Hodge complexes with the stated shifts, and $t=1$ gives de Rham cohomology. Derived completion at a retained $p$ computes the same object on $\frX_p$ by the comparison modulo each $p^a$ and passage to the limit, weight by weight. This argument does not require integral degeneration.

\subsection{Lisse towers}
Smooth proper base change gives finite locally constant cohomology for $K_{X,\ell,n}$ and identifies its geometric stalks by the actual pullback map with cohomology of geometric fibres \cite[Exp.~XVI, 2.1--2.2]{SGA4}, \cite[Tags 095T, 0GLI]{Stacks}. Here the modulus is invertible and the input sheaf locally constant finite. At the complex point the map of sites for analytification gives the equivalence
\[
 K_{X,\ell,n}|_{\C}\iso\RG(X(\C),\Lambda_{\ell,n})
              \simeq B_X\Lt \Lambda_{\ell,n}
 \quad\text{\cite[Exp.~XVI, 4.1]{SGA4}}.
\]
The comparison uses the pullback of sections, equivalently the transpose of restriction of the evaluation. Singular cochains compute sections since the compact smooth manifold is locally contractible. A finite CW model checks perfection and the scalar change. Keep the functorial sections for the maps. The comparison is equivariant for conjugation by naturality of the comparison of sites, with the action on points on the singular side.

Here is a check of the derived finiteness in this argument. For any geometric point of $S[1/\ell]$ choose a geometric generization over the generic point. The specialization maps of stalk complexes are equivalences by local constancy of each cohomology sheaf. The same generic calculation applies after embedding an algebraic closure into $\C$, by proper base change. Hence all stalks are perfect with the finite cellular amplitude bound, and the maps for $n\ge m$
\[
 K_{X,\ell,n}\Lt_{\Lambda_{\ell,n}}\Lambda_{\ell,m}\ra K_{X,\ell,m}
\]
are equivalences by the natural specialization square. It would be incorrect to assume the smaller coefficient ring flat over the larger one. A finite free bounded representative of a stalk lifts with its comparison map to an \'etale neighbourhood. Indeed maps out of it are computed by sections after tensoring with its dual, and the filtered colimit over neighbourhoods computes the stalk, by a bounded below injective resolution and exactness of filtered colimits. Shrink to kill the bounded finite locally constant cohomology of the cone. This proves local perfection. The transition maps are the canonical mates of coefficient change and so carry their composition homotopies.

For $p\nmid N$ and $\ell\ne p$ this gives the action of geometric Frobenius at $p$. Inverse arithmetic Frobenius acts as pullback by the base extension of the $p$-power map of $X_{\F_p}$ \cite[Tag 03SL]{Stacks}. Indeed absolute Frobenius after geometric extension combines that map and the field Frobenius and acts trivially with constant coefficients under the \'etale identification. Thus on $\Z_\ell(1)=\lim_n\mu_{\ell^n}$ our geometric element acts by $p^{-1}$. The dual twist has eigenvalue $p$.

\subsection{The complex edge}
Use analytification on forms followed by inversion of the inclusion of constants in the analytic de Rham complex. This gives
\[
 \mathrm{per}:D_X|_{t=1}\Lt\C\iso B_X\Lt\C
 \quad\text{\cite[Thm.~$1'$]{Grot}} .
\]
The Poincar\'e lemma and algebraic de Rham comparison apply to the smooth complex fibre. Conjugation of points combined with conjugation of coefficients preserves the analytic resolution, giving
$\mathrm{per}\circ(1\otimes\mathrm{conj})=(c\otimes\mathrm{conj})\circ\mathrm{per}$
where $c$ is the pullback on integral cochains. This equivariance is defined on the complexes. The integral lattice in degree $i$ is $H^i(B_X)/{\rm tors}$, whereas $B_X$ itself retains all torsion. The filtration is transported by $\mathrm{per}$ over $\C$. There is no required integral Hodge splitting. All of these constructions commute with pullback in $X$, with correction paths coming from functoriality of inverse image and the canonical maps on sections.

\section{The two gauge comparisons on maps}\label{gauge}
Fix $p\nmid N$, put $Y=Y_p$, $Z=\frX_p$ and abbreviate the gauge in \eqref{formula} by $E$. We use absolute stacks for the $p$-adic formal schemes. The unfiltered prismatic open has its sheaf $\OO_\prism$ with prism ideal $I$. On the Laurent chart put $\mathcal D=(\OO_\prism[1/I])^\wedge_p$. We write a superscript $L$ for extension to this coefficient. The Frobenius on a Laurent coefficient ring sends a generator $x$ of $I$ to a unit there, since $\varphi(x)\equiv x^p\bmod p$.

\begin{proposition}\label{basechange}
$E$ is perfect. Its pullbacks to the Hodge-filtered de Rham and prismatic charts of $Y$ identify with
\[
 R(g^{\dR,+})_*\OO\quad\text{and}\quad P=R(g^\prism)_*\OO .
\]
In both cases the map is adjoint to the pullback of evaluation. The open restriction carries the meromorphic Frobenius of the gauge. In particular evaluation $g^*P^L\to\mathcal D$ after Laurent extension is a morphism with Frobenius.
\end{proposition}
\begin{proof}
$Z$ is the completion of a proper smooth scheme after base change to $\Z_p$. It is proper smooth over $\Spf\Z_p$, quasi-compact and separated, bounded for $p$-torsion and $p$-quasisyntomic by flatness and the smooth cotangent complex. Apply \cite[Prop.~B.0.1]{Hauck} with the perfect unit. Apply Lemma A.0.6 there to pass from syntomic to Nygaard, then Lemma A.0.7 for the filtered chart and Corollary A.0.4 for the prismatic open. The input unit, also on the intermediate pullbacks, is bounded below. These are the base change transformations in the indicated cartesian squares, which proves the assertion about their transposes.

For the last assertion we fix the precise construction of the open transition. Section~\ref{legs} uses the two open restrictions of a single graded object, constructed on the initial-prism tests before inverting the ideal. It works for a perfect gauge, and for its pullback on the rooted tests over $Z$. Pulling back a map of gauges gives a map of these diagrams, including the matching of the two opens. The unit has the ordinary ring transition. Apply this procedure to the original syntomic counit, whose prismatic restriction is the counit just identified. After Laurent extension this gives the equivariance claimed here. The construction of the two opens uses the first assertion of the proposition to identify their values for $E$. It uses neither the localized adjunction below nor the identification of integral Frobenius. For comparison see \cite[Rem.~6.3.4]{Bhatt} and \cite[Lemmas 2.3 and 4.4]{Pent}. We check the two arrows on charts in Section~\ref{legs}.
\end{proof}

\subsection{Filtered comparison with its natural map}
The first value in Proposition~\ref{basechange} identifies with the completed $D_X$ by \cite[Thm.~2.1.3]{Hod}, \cite[Thm.~2.5.6]{Bhatt}. We detail the compatibility on maps. Work modulo $p^a$ on an affine smooth chart with \'etale coordinates $x_1,\dots,x_e$ and pull the filtered stack back to the graded line. Its usual atlas is the chart times the line. In the nerve the arrows out of one vertex have divided power coordinates $z$ of weight one, and the other point is $x+tz$. This is the quotient for the divided power additive group acting by $t$ times its ordinary coordinate, as in the proof of \cite[Thm.~2.5.6]{Bhatt}. For an \'etale chart pull back at the first vertex. The displacements are nilpotent at each finite level by the factorial divisibilities, so there is unique \'etale lifting in the specified branch. These atlases give flat covers. All vertices detect the same open sets.

In degree $q$ of the old nerve, adjoin a last vertex $y=x+tz$ and differentiate only in these last arrow variables. Over the old coordinate ring take the divided power polynomial algebra with exterior symbols $dz_j$ of weight and cohomological degree one, with
\[
 d_z z_j^{[m]}=z_j^{[m-1]}dz_j\quad(m>0),\qquad d_z(dz_j)=0 .
\]
The binomial formula gives a derivation. Use alternating forms also at two. View the symbols as the coordinate basis of the last vertex forms, rescaled so that
\[
 d_z h(y)=t\sum_j(\partial_j h)(y)dz_j.
\]
This identity follows on coordinates and extends by \'etaleness. For a map with target coordinate $h$ use $tz'=h(y)-h(x)$ and cancel $t$ in the universal divided power polynomial chart. Translation of the old reference vertex is a special case of the compatibility of the differential, since the old parameters are held fixed. For divided powers check the chain rule by cancelling factorials on the $p$-torsion-free completed lifts, then reduce. The universal rings are completions of free divided power extensions with $t$ regular modulo each $p^a$. The morphisms here all come from the given smooth formal lifts. Thus this construction respects arbitrary pullbacks between the charts, even with singular Jacobian.

The resulting cosimplicial differential graded algebra receives the old functions and also the constant cosimplicial Rees algebra of forms at $y$. The first map is an equivalence termwise by the one-variable contraction $z^{[m]}dz\mapsto z^{[m+1]}$ and tensor product. For the second, at each fixed form degree insert the last vertex among the old ones. This is an extra degeneracy of the augmentation, since those forms come from the last vertex. Hence totalization in that direction gives the augmented term. The finite form range suffices, without requiring the contraction to commute with the form differential. Both augmentations are multiplicative. The displayed form complexes are bounded and flat termwise over the graded base at each finite level, by smoothness and the divided power bases. Their ordinary tensor products therefore compute the derived ones. Totalize as algebra objects in the derived category, with its coherent commutative structure. No strict commutative product on alternating normalization is required.

The augmentations are natural for refinements and maps of affines, so finite Zariski descent, then passage to all $p^a$, gives the comparison as a natural equivalence. In particular the map on sections is compatible with restriction to every affine and pulling back forms. Combined with Proposition~\ref{basechange} it gives the first diagonal edge.

\subsection{Why Laurent extension preserves the evaluation}
We give an argument before taking any Frobenius equalizer. Compare \cite[Thm.~5.8]{GL} for the functorial comparison with Frobenius. Here the specified map will be needed even on probes for which no chosen integral model is given.

\begin{lemma}\label{laurent}
For every perfect Laurent crystal $H$ on $Y$, pullback followed by the extended prismatic counit induces an equivalence
\[
 \Map_{\mathcal D_Y}(H,P^L)
       \iso \Map_{\mathcal D_Z}(g^*H,\mathcal D_Z).
\]
\end{lemma}
\begin{proof}
Use the initial-prism descriptions and quasisyntomic descent of \cite[Ex.~2.5--2.6, Props.~2.7, 2.13--2.14]{BSF}, which include perfect complexes and the completed Laurent coefficient. This computes sections too, by mapping from the unit. Take the quasisyntomic cover $\OO_C/\Z_p$, $C=\widehat{\overline{\Q}_p}$. Its completed \v Cech rings $B'$ are $p$-flat, quasisyntomic by base change and composition, algebras over a perfectoid vertex and semiperfect modulo $p$. The last assertion follows on the ordinary tensor products modulo $p$ by taking roots of each factor. They are thus quasiregular semiperfectoid. Write $A=\prism_{B'}$ for the discrete initial prism and orient the ideal $(x)$ from the perfectoid vertex. Put $Z_{B'}=Z\times_Y\Spf B'$ with completed base change.

Evaluation of $P$ at $A$ is
\begin{equation}\label{ptest}
 P_A\simeq\RG((Z_{B'})_\prism,\OO_\prism)
       \simeq R\Gamma_\prism(Z_{A/(x)}/A).
\end{equation}
Here is a check of the hypotheses and of the map in \eqref{ptest}. Use \cite[Props.~8.15 and 8.16(2)]{BLP} on these quasi-compact, quasi-separated $p$-quasisyntomic formal schemes. After any discrete $p$-nilpotent base change the maps on affine opens are smooth, hence relatively quasisyntomic. We use clause (2) deliberately. For an affine chart over a base $R$, finite generation of the differentials over the algebra of the chart need not imply finite generation over $R/p$ as in the printed condition (1). Already $\F_p[X]\,dX$ is infinite dimensional over $\F_p$.

The first proposition identifies quasi-coherent objects on prismatization with crystals, and the second identifies the right adjoint on the unit. More explicitly, in the direction of maps of rings, forgetting the $Z$-point gives a right Kan extension whose value at $(A,I)$ is the limit of the rings $D$ on tests $(D,J,z)$ under $(A,I)$. This is the sections cone on the relative prismatic site of $Z_{\bar A}$, $\bar A=A/I$. The structure sheaf satisfies descent. Relative base change and smooth proper perfection in \cite[Thm.~1.8]{BS} make this cone a perfect crystal, so the adjunction restricts to cartesian objects. Its counit is projection of the cone extended linearly. For the comparison with the relative stack use \cite[7.19--7.20 and 7.22]{BLP}. The special fibre is of finite type over the base. The completed cotangent complex of the composite over $A$ has amplitude in $[-1,0]$ since a Cartier quotient is followed by a smooth map.

On the indicated initial prism a map to $(D,J)$ amounts to a map $B'\to D/J$ by \cite[7.10]{BS}. Adding $z$ identifies the tests with the absolute site of $Z_{B'}$, with the same covers. This uses $B'\to A/(x)$, without assuming equality. This proves \eqref{ptest} with its evaluation, including its compatibility under changes of test.

Consider the actual extension of sections
\[
 P_A\Lt_A A[1/x]^\wedge_p
      \ra \RG((Z_{B'})_\prism,\mathcal D_Z).
\]
Both sides are derived complete, on the left by perfection, on the right by limits. Reduce modulo $p$, which commutes with all the limits by the cofiber formula. Take a finite smooth coordinate affine cover, with affine intersections refined if needed. On each such affine adjoin all $p$-power roots of the coordinates and complete. These are quasisyntomic covers. The finite stages are faithfully flat monic complete intersections, the cotangent bound persists by filtered colimits modulo $p$, and reduction modulo $p$ is semiperfect by the relative Frobenius isomorphism for \'etale maps. At each nerve index the same assertions follow by complete flatness, base change, and taking roots on tensor factors. Thus all nerve indices admit discrete initial prisms.

On each such term the generator of the test ideal generates the new ideal and reduction of completed Laurent extension is flat localization of the derived reduction. The reductions at every index are uniformly bounded below, already by $-1$ for the discrete unit. At totalization stage $q$ the new fibre is the normalized summand shifted by $[-q]$, with lower bound $q-1$, by splitting the codegeneracies. Each fixed cohomological degree therefore stabilizes at finite stages before and after localization. Exact localization commutes with those finite limits, proving the assertion modulo $p$ and hence integrally. Finite open descent gives the result on $Z_{B'}$.

On this test move the perfect module $H_A^\vee$ through sections by duality. Equivalently check this operation on the free line and pass to its thick closure. The equivalence obtained is composition with the localized evaluation. Descent over the first cover proves the lemma. No exchange of arbitrary localization with an infinite product has been used.
\end{proof}

\begin{proposition}\label{etmate}
There is a natural equivalence $T_{\Et}E\simeq K_{X,p}|_{\Q_p}$ under which the evaluations correspond.
\end{proposition}
\begin{proof}
Take $H$ with Laurent Frobenius. The map in Lemma~\ref{laurent} intertwines the operations on mapping spectra given by Frobenius pullback and conjugation with the Frobenius identifications. This follows from the last assertion of Proposition~\ref{basechange}. Take homotopy equalizers against the identity. By \cite[Cor.~3.7]{BSF} on both bounded formal schemes, the result is precisely the equivalence on every derived lisse probe on $Y_\eta$ given by pullback to $Z_\eta$ and evaluation against the constant $\Z_p$. This equivalence of categories is natural by extension to perfected prisms and comparison there.

On the column side, proper base change first gives the algebraic direct image over $\Q_p$. The comparison of formal completion with analytification is the morphism of \cite[p.~544, (iv)(d)]{HubFormal}, restricted to the analytic generic fibre. Here the closed subset upstairs is the inverse image of the special point, and the morphism is proper, so the comparison is an isomorphism on the entire generic fibre. The comparison by analytification is an equivalence at each finite level by Huber's theorem as stated in \cite[Thm.~9.3]{Sch}. The modulus $p^n$ is invertible in the characteristic zero field and the input is finite locally constant. The algebraic and analytic direct images used here have their comparisons adjoint to pullback of evaluation.

For the site in \cite[Notation~3.1]{BSF}, the associated diamonds are locally spatial and have the \'etale sites of the analytic spaces by \cite[Def.~15.5 and Lemma~15.6]{Diam}. Pullback from \'etale to quasi-pro-\'etale is fully faithful on bounded below complexes by Proposition~14.10 there. The map of generic fibres is quasi-compact and quasi-separated. Thus Corollary~16.7 there identifies pullback of the \'etale direct image with direct image of the pullback at every finite level. Neither of the last two assertions requires the torsion of the sheaf to be prime to $p$. For the locally noetherian adic convention compare \cite[Cor.~3.17(i)--(ii)]{Sch} with \cite{Scherr}. There is no need to identify the two entire pro-\'etale topoi.

For clarity, write $L_a$ for the pulled-back finite levels and $\Lambda_a=\Z/p^a$. Their derived limit recovers $L_b$ on derived reduction modulo $p^b$. Indeed for $a\ge b$ the extra kernel in the two-term multiplication-by-$p^b$ complex on $\Lambda_a$ identifies with $\Lambda_b$ by multiplication by $p^{a-b}$. Its transition is multiplication by $p$. After tensoring over $\Lambda_a$ with $L_a$ this extra system is still pro-zero by the reduction equivalences. Derived reduction commutes with the limit by the cofiber formula. The uniform bounds of Section~\ref{classical} give a bounded limit at the analytic point. This can be tested after the cover by the point over $\widehat{\overline{\Q}_p}$ on weakly contractible objects as in the proof of \cite[Prop.~14.10]{Diam}. Sections there are exact and a sequential derived limit adds at most one degree. In particular the completed column is lisse in the sense used here, since its reduction modulo $p$ is finite locally constant in cohomology. The argument for source lisse towers on $Z_\eta$ is local on spatial opens. Take a strictly totally disconnected quasi-pro-\'etale cover as in \cite[Prop.~11.24]{Diam} and the acyclic basis in the proof of \cite[Prop.~14.10]{Diam}. We use derived $p$-completed pullbacks and tensors of these complexes. Their comparisons are tested on finite reductions by completeness.

The direct-image functor on the quasi-pro-\'etale site is a right adjoint and preserves the limit of the finite coefficient systems. The limit upstairs is the completed constant coefficient. Consequently the restricted column represents the same probe functor with these evaluations. Yoneda gives the asserted edge, including the reduction and composition homotopies.
\end{proof}

\subsection{Assembly}
For clarity, here is the coherence argument. In a diagram of categories with pullbacks $f_i^*$, suppose at every vertex and overlap that $L_i$ represents
\[
 Q\longmapsto \Map(f_i^*Q,\unit).
\]
Assume restriction of its evaluation to an overlap, using the given commutation of pullbacks, represents the same functor there. Then the two restrictions of $L_i$ have a contractible space of identifications \emph{with their evaluations}. In fact each is a terminal pair in the category of elements of that functor. Using those identifications in the graph limit and taking limits of the local mapping-space equivalences gives a representing object with its counit. This argument only needs representability against the unit.

For the filtered vertex on $X$ use sheaves of graded modules over $\mathcal R_H\Omega^\bullet$, locally in the thick subcategory generated by free weight shifts. Maps from a pulled-back finite base probe into the unit are computed by \eqref{formula}, first on free shifts then by exactness and retracts. To see the filtered edge on the required source probes, take a smooth affine. Its sheaf algebra has the ordinary graded complex of forms for its derived sections, by acyclicity of the individual terms. Thus extension of scalars from those sections is fully faithful on the perfect category, by the same free-shift argument. The two augmentations above give the edge on endomorphisms including all weights, hence on these local subcategories by extension of scalars. Here the local construction is made on the thick subcategories:
the maps on graded sections specify extension of scalars on free shifts
and their mapping objects. Full faithfulness on all pairs follows by
cones and retracts in each variable. The restriction identifications on
free shifts are canonical on refinements. Sheafifying on this affine
basis therefore gives the edge on objects which belong to these
subcategories locally. No generation by the unit on the entire stack
is assumed. At the complex edge use extension to analytic forms and the Poincar\'e lemma. On the other source charts take the same kinds of coefficients as on the base, on the respective inverse images, including lisse complexes on $X(\C)$ with its real action. All the required pullbacks preserve units. The classical comparisons and Propositions~\ref{basechange} and \ref{etmate} verify the hypothesis on the evaluations. In particular the limit represents the probe functor on the corresponding diagrams.

Products can be read off from the same evaluations. For a finite
family of probes with maps into the representing object, take the
tensor of the adjoint evaluations and then multiply in the unit:
\[
 f^*(\bigotimes_i Q_i)\simeq\bigotimes_i f^*Q_i
 \longrightarrow\bigotimes_i\unit\longrightarrow\unit .
\]
This includes the empty family. Regrouping and permutation are coherent
by the laws of the unit, and the restrictions on the graph preserve
the formula. Yoneda thus gives the lax symmetric monoidal structure
and compatibility of cup products. This argument alone asserts no
strong K\"unneth equivalence for arbitrary inputs.

For $h:X'\to X$ over $S$, pullback sends a map $f^*Q\to\unit$ to the map for $f'=fh$. These transformations compose with the coherences of pullback. Fully faithful Yoneda yields the contravariant maps with the same coherences. Equivalently one can perform this construction for each vertex and overlap simultaneously and then take the graph limit. In particular the maps on vertices are the usual ones. Upon restricting a rectangle the evaluation maps either undergo the base changes just checked or remain unchanged at a retained point. For $S_M\to S_N$ the finite set removed consists of primes dividing $M$ that do not divide $N$. The full rectangle for $S_M$ is this geometric restriction with coefficient axis intact, so the same argument identifies the object for $X_{S_M}$ and its maps. Base change followed by pullback gives the assertion also for morphisms over smaller integer opens.

\section{An integral modification with a closed marking}\label{legs}
Fix a bounded prism $(A,I)$ over $Y$. Locally write $I=(x)$ and put $\bar A=A/I$. The graded ring
\[
 C_A=\bigoplus_{j\in\Z} I^{\max(j,0)}t^{-j}
       \subset A[t,t^{-1}]
       \qquad\text{has presentation}\qquad A[t,v]/(tv-x)
\]
in this orientation, with $v=x/t$. To avoid an orientation, use the positive line $I$ acting in weight one. The two open values of a graded complex $M$ mean weight zero after inverting $t$ or the positive line, and will be denoted $M_t,M_v$. The closed marking is restriction at $v=0$, over $\bar A[t]$. Quotients of complexes are derived.

In particular, put $C_n=C_A/(p,I)^nC_A$ and $M_n=M\Lt_{C_A}C_n$. At finite thickness the marked value is
\[
 M_n\Lt_{C_n}(\bar A/p^n)[t]\simeq
 (M\Lt_{C_A}\bar A[t])\Lt_{\bar A}\bar A/p^n .
\]
This is transitivity of scalar extension. Taking the cone of $v$ on $M_n$ could introduce extra cohomology, since $v$ can be a zero divisor on $C_n$.

\subsection{Effectivity in weights}
We need an algebraic complex on this ring. Inverting an element in a system of reductions on which that element is nilpotent would lose the transition.

\begin{lemma}\label{eff}
Passage to all thickenings modulo $(p,I)^n$ is an equivalence from graded perfect complexes over $C_A$ to compatible systems of graded perfect complexes there.
\end{lemma}
\begin{proof}
Each weight of the ring is finite projective over $A$, which is classically complete by \cite[Lemma 3.7]{BS}. This proves full faithfulness on free shifts and then on perfects. Take the limit of a system weight by weight. The resulting $M_j$ are perfect over $A$ and reduce correctly by \cite[Tag 0CQG]{Stacks}, applied to the weights. Its hypotheses hold because the transition kernels are nilpotent, the maps surjective and the reductions cartesian. The resulting graded $C_A$-module has the prescribed reductions, by the same check on weights since $C_A$ is flat over $A$.

Multiplication by $t$ is an equivalence in the low tail, and multiplication by the positive line in the high tail. This holds on the first thickening by checking free shifts and passing to their thick closure. Lift the equivalences by Nakayama on the perfect weights. Put
\[
 T=C_A/(t)=\operatorname{Sym}_{\bar A}(I/I^2),\qquad
 U_j(M)=R\underline{\Hom}_{C_A}(T,M)_j
       =\operatorname{fib}(t:M_j\to M_{j-1}).
\]
We claim that $U_j(M)$ is perfect over $\bar A$. The dual of $T$ as a $C_A$-module is a cohomological and weight shift of $T$, also with its $T$-action. Indeed $t$ is regular and its two-term resolution gives a single nonzero cohomology module with this action. Tensoring the dual with $M$ computes the internal Hom $T$-linearly. Hence the derived reduction of $U_j(M)$ over $\bar A$ to $\bar A/p^n$ is a shifted weight of $M\Lt_{C_A}(T/p^n)$ since $T$ is $\bar A$-flat. This is perfect by factoring through the $n$th thickening. The fibre expression is derived $p$-complete. Its limit of derived tensors with the ordinary quotients recovers it, since the extra homology $\bar A[p^n]$ of the multiplication complexes has transition multiplication by $p$ and is pro-zero even after derived tensor by bounded torsion. Apply Tag 0CQG again.

Choose $a$ in the low tail. Map the free extension of $M_a$ in weight $a$ to $M$ by evaluation. The cone $L$ vanishes in weights at or below $a$, retains a high positive tail and has all $U_j(L)$ perfect over $\bar A$ by exactness. When $L$ vanishes below $j$, evaluation $U_j(L)\to L_j$ is an equivalence on forgetting to $A$. Extend $U_j(L)$ freely over $T$ beginning in weight $j$ and map it to $L$ by right adjunction for $C_A\to T$. This source is perfect over $C_A$ since $t$ is regular. Its cone vanishes through $j$. Every positive tail step from $k$ to $k+1$ with $k\ge j$ that was invertible for $L$ remains so, since the positive line acts invertibly on the source in that range. Repeating up to the original high threshold for $L$ thus suffices. The last cone is zero by propagation. The argument uses the ideal line without choosing a global generator.
\end{proof}

\subsection{The three restrictions}
For a perfect gauge on $Y$ with prismatic value $P$ and filtered value $D_H$, we construct a cartesian graded perfect $M=M(A)$ with
\begin{equation}\label{three}
 M_t\simeq\varphi_A^*P_A,\qquad M_v\simeq P_A,\qquad
 M/(v)\simeq D_H\hL_{\Z_p}\bar A .
\end{equation}
The last expression is on the graded line, algebraized weightwise. For $E$ it is simply $D_X\Lt\bar A$ over the appropriate ground ring. Specialization at $t=1,v=0$ gives the marked comparison of the source with the unfiltered value over $\bar A$.

Here are the ring maps and the inputs fixing their conventions. On the completed \v Cech powers $B'$ used above and on the rooted tests over them, put $A=\prism_{B'}$. For these $p$-flat quasiregular semiperfectoids the absolute Nygaard steps in positive weight are $N^j A=\varphi^{-1}(I^j)$, with $N^j A=A$ below and at zero. The composite $A\to A/N^1 A=B'\to\bar A$ is $\varphi\bmod I$ by the degree zero case of the divided Frobenius comparison \cite[Thm.~12.2]{BS}, \cite[\S\S5.6--5.7]{BL}. Use the filtered prism presentation of the Nygaard stack in \cite[Prop.~6.10.3, Thm.~6.11.7]{GM}, also \cite[3.2.8--3.2.10]{MM}. Pull back the Nygaard restriction along the graded map
\begin{equation}\label{ree}
 \bigoplus_j N^j A\,t^{-j}\longrightarrow C_A,\qquad
 zt^{-j}\longmapsto\varphi(z)t^{-j}.
\end{equation}
This is defined on the formal charts since $\varphi(I)\subset (p,I)$. Apply Lemma~\ref{eff} on the target ring only.

At $t=1$ this is unfiltering followed by scalar Frobenius. On the positive open it is filtered Frobenius to the invertible powers of the ideal followed by weight zero. These are the two restrictions of the presentation, with their gauge identification. At $v=0$ positive weights vanish and weight zero acts through $B'\to\bar A$. This is the filtered de Rham section at the ordinary $B'$-point, pulled back to $\bar A$, by the section in the filtered prism presentation \cite[Prop.~6.10.3]{GM}. Restricting from the base gives exactly the third value of \eqref{three}. The two paths to the intersection are obtained from the same restriction of \eqref{ree}. This proves the assertions on the tests, including compatibility with arbitrary changes $x\mapsto ux$, $v\mapsto uv$ for units $u$.

The perfect prism of $\OO_C$ covers the final prism sheaf of $Y$ by \cite[Ex.~2.6]{BSF}. Its multiple intersections are the initial prisms just used, by the mapping property for tuples of points. On any base prism pull this cover back and descend the graded complexes. For the Nygaard charts the covering assertion is \cite[Cor.~6.12.5]{GM}. Completely faithfully flat maps are faithfully flat on each successive $(p,I)$-thickening, by reduction to the first quotient and the nilpotent filtration flatness criterion. Maps of prisms carry the ideal line to the ideal line. The graded rings on the thickenings are therefore base changes of the graded rings before reduction, weight by weight. Apply flat descent of perfect complexes equivariantly at finite thickness and then Lemma~\ref{eff}. This descends the restrictions too, computed algebraically, because their formulas commute with extension of scalars. The open values are perfect over $A$ and the closed value is graded perfect over $\bar A[t]$, on which full faithfulness after completion is immediate on free shifts. In particular this procedure does not need every prism cover to be ordinarily flat. All equivalences and the overlap paths come along by descent of mapping spaces. On $A[1/I]$ the change between the opens is precisely the comparison used for the meromorphic restriction, since it identifies the two Nygaard restrictions by the gauge isomorphism and \eqref{ree}.

\paragraph{Comparison of the two open maps.}
Put $T=\bigoplus_j N^jA\,t^{-j}$ on the formal chart of \eqref{ree}, and let $L$ be the Nygaard restriction there. Denote unfiltering by $j_-^*$ and the Hodge--Tate open by $j_+^*$. With $\pi$ the projection to the prism stack, $\pi j_-=\id$ and $\pi j_+=\varphi$ in these conventions, see \cite[Rem.~5.3.11]{Bhatt}. Use $L_0$ for the completed weight-zero term on this test. Restricting the graded evaluation $T\otimes_A L_0\to L$ along \eqref{ree} gives
\[
  \varphi_A^*L_0\ \longrightarrow\ M_0\
     \longrightarrow\ M_t\oplus M_v
     \simeq \varphi_A^*j_-^* L\oplus j_+^*L .
\]
Pullbacks at this step are completed. At $t=1$ the composite is the scalar Frobenius pullback of unfiltering. On the positive open it is the adjoint of restriction over Frobenius. These are respectively the arrows $b,a$ of \cite[Rem.~6.3.4]{Bhatt} on the chart. Both maps out of $M_0$ become equivalences on algebraically inverting $x$, since $tv=x$.

We first justify derived reduction of the source on these tests.
The Hodge--Tate calculation in \cite[7.10]{BS} and $p$-flatness of $B'$
give $p$-flatness of $\bar A$. The successive line quotients give
$p$-torsion-freeness of each $A/I^j$, hence of $A$ by separation.
For $j>0$, Frobenius embeds $A/N^jA$ additively in $A/I^j$.
Thus $N^jA/pN^jA$ injects into $A/pA$. As $x$ is regular on $A$
and $\bar A$ is $p$-flat, $x$ acts injectively on $A/pA$.
It follows that $p,x$ is a regular sequence on the positive
pieces too. The Koszul resolution proves Tor-independence for reduction
to $A/(p,x)$. The filtration of $A/(p,x)^n$ has graded pieces free over
$A/(p,x)$, so the same result holds at every finite thickness. Thus the
ordinary graded reductions of $T$ compute the derived ones here.

Here is the extra check needed for the source of the correspondence. For $r$ sufficiently large the map $L_{-r}\to j_-^*L$ given by $t=1$ is an equivalence. On the first $(p,x)$-thickening this holds for free graded shifts because the nonpositive pieces of $T$ are free with basis the corresponding powers of $t$. It passes to finite cones and retracts, hence to a perfect complex on the affine graded chart. With the same $r$, the cofiber vanishes on each nilpotent thickening by derived reduction to the first one, since taking a fixed weight and unfiltering commute with this base change. Passing to the limit proves the assertion. Choose the orientation from the perfectoid vertex. Frobenius there is bijective, hence there is a $y\in N^1A$ with $\varphi(y)=x$. Multiplication by $t^r$ from $L_0$ to $L_{-r}$ and by $(y/t)^r$ back has both composites $y^r$. Consequently after scalar Frobenius the arrow $b$ is invertible off $(x)$. It follows that the change from $M_t$ to $M_v$ off the leg is $a b^{-1}$, before the gauge matching. This proves the comparison on these charts. It does not identify the two middle terms integrally for arbitrary gauges.

In particular the defining operation is descent of the graded object and its markings, followed by the change of algebraic opens. All operations respect morphisms and tensor products. After completed Laurent extension this also computes the local construction of \cite[Constr.~6.3.1]{Bhatt}. Modulo $p^a$ away from $x$, the element $y$ becomes a unit since $y^p\equiv x\bmod p$. The two sections then give the unfiltered and Frobenius restrictions. Descent uses \cite[Props.~2.13--2.14]{BSF}. No base change for a single global quasi-coherent right adjoint $R\pi_*L$ is assumed.

\subsection{Bounds, composition and the actual Frobenius}
Now take $E$ from \eqref{formula}. Its closed marking modulo $t$ has weights in $[0,d]$. The complex $M/t$ over $\bar A[v]$ locally is bounded below in weights by graded perfection. Since its reduction modulo $v$ vanishes below zero, induction gives the same vanishing before reduction. Therefore $t:M_j\to M_{j-1}$ is invertible for $j\leq0$. Likewise $M/v$ vanishes above $d$, so the positive line gives equivalences from weight $j$ to $j+1$ for $j\ge d$. It follows that
\[
 M_0\simeq M_t,\qquad M_d\simeq I^d\otimes M_v .
\]
The integral transition $\Phi:\varphi_A^*P_A\to P_A$ is localization $M_0\to M_v$. The reverse $\Psi:I^d\otimes P_A\to\varphi_A^*P_A$ is multiplication by $t^d$ on $M_d$. The composites $\Phi\Psi$ and $\Psi(1\otimes\Phi)$ are the maps induced by $I^d\to A$ on the respective complexes.
This is an assertion in the derived category, with no implication of
injectivity on cohomology. Indeed in an orientation they use $t^dv^d=x^d$ or $v^dt^d=x^d$. These are identities of module operations with their homotopies. The $n$-fold transition from $\varphi_A^{n,*}P_A$ is defined by successive pullback and composition, invertible off the union of the vanishing loci of $\varphi^j(x)$ for $0\le j<n$. The inverse bound uses the corresponding product of $d$th powers. No endomorphism of a single localization is required.

The distinction between this map and its Laurent restriction is important. On $A/I$ the identity and zero already agree after inverting $I$. Let $c:g^*P\to\OO_\prism$ denote the prismatic counit. On rooted tests over $Z$ the syntomic counit restricts to a map of the graded objects just constructed. Both objects there satisfy the lower bound zero, by pullback for the first and directly for the unit. Naturality of the operation $M_0\to M_v$ gives the integral square
\begin{equation}\label{intsquare}
 c\circ g^*\Phi\simeq
 (\varphi^*\OO_\prism\to\OO_\prism)\circ\varphi^*c .
\end{equation}
The arrow on the right linearizes the ring Frobenius. These paths hold on the full diagrams of covers, including changes of the chosen perfectoid vertex, since the ring map \eqref{ree} is natural. They descend by the perfect crystal comparison used in Lemma~\ref{laurent}. Under adjunction the right side is precisely the map induced by ring Frobenius on the sections over each base prism. Indeed evaluation at every test of the sections diagram followed by that ring map is its defining cone. This proves that $\Phi$ is the integral prismatic Frobenius, before passing to any equalizer or inverting any element.

\section{The residue, vector degrees and the untilt}\label{degrees}
At the crystalline point $r=(\Z_p,(p))$, base Frobenius is the identity. On a relative test $(D,J,z)$ under $r$, one has $J=(p)$. Put $X_0=X_{\F_p}$. In the ring direction $\varphi_D$ gives a morphism from $(D,J,z)$ to $(D,J,F_{X_0}z)$ because it induces the absolute Frobenius modulo $p$. The projection of the cone in \eqref{ptest} at $z$ followed by $\varphi_D$ is thus the projection at $F_{X_0}z$, naturally on the entire diagram. This identifies the action in \eqref{intsquare} with pullback by absolute Frobenius of the special fibre. Applying \cite[Thms.~1.8(1), 5.2 and Rem.~5.3]{BS} gives
\[
 \bigl(\RG_{\cris}(X_{\F_p}/\Z_p),F\bigr)
\]
with its \emph{linear} crystalline Frobenius. For a perfect extension $k/\F_p$ base change gives $F\otimes\sigma$ on the Witt extension, with $\sigma$ the Witt Frobenius. The crystalline comparison uses $\varphi^*P$ there, as in \cite[Thm.~1.8]{BS}. Base change from the prime field identifies this twist canonically. Over a degree $r$ field the $r$th iterate is linear. The action $1\otimes g$ of field descent is retained separately. Indeed for odd $p$ the linear lines $1,-1$ become isomorphic as semilinear objects after geometric extension by multiplication by the Teichm\"uller lift of a nonzero trace-zero element of $\F_{p^2}$. It is descent that rules out this identification over the given field.

The unfiltered de Rham section at the base is the point $(\Z_p,(p))$. On the relative stack this description uses the Witt Frobenius presentation of the additive de Rham quotient as the \emph{derived} Witt quotient by $p$, \cite[Rem.~7.9 and Thm.~7.20]{BLP}. The smooth special fibre has finite type and smooth cotangent complex as required for the comparison. Thus the same pullback of evaluation gives a natural comparison to the de Rham complex of the lift, computed by the divided power resolution of Section~\ref{gauge} at $t=1$. For any prism its other unfiltered specialization in \eqref{three} is
\begin{equation}\label{closed}
 (\varphi_A^*P_A)\Lt_A\bar A\simeq
             D_X|_{t=1}\Lt\bar A .
\end{equation}
In particular this uses the source of the linearization, in line with \cite[Thm.~1.8(3)]{BS}. These are the comparison maps we use, fixed by the section and its restrictions. The usual lift comparison \cite[Cor.~3.8]{BdJ} also gives the equality of rational dimensions used below. We require no rigidity assertion identifying every independently specified natural transformation to a lift.

\subsection{What can be taken in a single degree}
Call a degree split on a chart if its cohomology is finite projective and commutes with arbitrary scalar change of the perfect complex on that chart. Scalar changes in this test are maps of ordinary discrete chart rings, taken level by level on formal charts. The tensor products remain derived. No assertion about arbitrary derived target rings is intended. Include the graded condition on a graded chart. For an integral group over a discrete valuation ring write its torsion count for the number of nonzero torsion elementary divisors.

\begin{proposition}\label{split}
For $i\ge0$ and fixed good $p$ the following tests hold.
\begin{enumerate}
\item On all prismatic charts the degree is split exactly when crystalline degrees $i$ and $i+1$ over $\Z_p$ are free.
\item On all graded modification charts, and on the Nygaard presentation of the gauge, the test is freeness of every group $H^a(X_{\Z_p},\Omega^j)$ with $a+j=i$ or $i+1$. This is also the test on the ordinary Hodge Rees line at $p$.
\item At the Betti complex localized at $\ell$ and on the full tower with its integral stalk and all finite reductions, the test for split integral degree and ordinary reduction is absence of $\ell$-torsion in the two Betti degrees $i,i+1$.
\end{enumerate}
On the common range the maps of the diagram give maps of the resulting vector objects.
\end{proposition}
\begin{proof}
For any perfect complex $L$ and a non-zero-divisor $z$ on the base, multiplication gives
\[
 0\to H^i(L)/z\to H^i(L\Lt A/(z))\to H^{i+1}(L)[z]\to0 .
\]
For the first test take the Breuil--Kisin prism $D_0=\Z_p[[u]]$, $x=u-p$, $\varphi(u)=u^p$. Specialize by $u=0$ to the crystalline prism. Write $Q_i=H^i(P_{D_0})$ of generic rank $b_i$. Frobenius is flat with basis $1,u,\dots,u^{p-1}$. At the prime $(u)$ the transition is invertible and pullback preserves that localization. Finite torsion length in this discrete valuation ring would be multiplied by $p$ and unchanged, so vanishes in every degree. Thus $b_i$ is the rational crystalline dimension. The closed fibre dimension is $b_i$ plus the torsion counts of the two crystalline groups, by the displayed sequence. Cancel unit entries of a finite free representative over $D_0$. In this minimal representative the term of degree $i$ has exactly the closed fibre dimension. Equality to $b_i$ forces both incident differentials to vanish generically, hence over the domain. This proves splitting, and conversely scalar change to the residue field forces equality.

For the second test use $A=A_{\inf}(\OO_C)=W(\OO_C^\flat)$ and $I=\ker\theta$. Here $\theta$ is Fontaine's map to $\OO_C$. Choose compatible roots $p^\flat$ of $p$, giving $D_0\to A$ by $u\mapsto[p^\flat]$. This is injective by the least nonzero exponent and valuation modulo $p$, then $p$-adic separation. $C_A$ embeds in the Laurent polynomial domain and is graded local with homogeneous maximal ideal $(\mathfrak m_A,t,v)$. The generic rank is again $b_i$, as seen by inverting $t$. The closed dimension by \eqref{three} is
\[
 \sum_j\dim_{\F_p} H^{i-j}(X_{\F_p},\Omega^j).
\]
The characteristic zero sum is $b_i$ by Hodge degeneration for smooth proper varieties, for instance \cite[Thm.~8.4]{Sch} for the trivial coefficient on the smooth proper generic analytification over $\Q_p$, and proper coherent comparison. No projectivity is required. Base change of the Hodge complexes now shows that the excess is exactly the sum of the two sets of Hodge torsion counts. Homogeneous cancellation proves the assertion there, and the same argument with $t$ alone works for the Rees line. Over $\OO_C$ the Nygaard ideal powers are $\varphi^{-1}I^j$. Thus \eqref{ree} is an isomorphism by perfectness of the prism. This tests the actual Nygaard chart. The higher \v Cech terms receive a vertex, so the split degree persists there. Use the completely flat cover of \cite[Cor.~6.12.5]{GM} and the two open identifications for the gauge. In split degrees the homogeneous generators of weight $j$ occur with multiplicity $\operatorname{rank}H^{i-j}(X_{\Z_p},\Omega^j)$. A free shift of weight $j$ gives transition $x^j$ in the two adapted bases. These need not be one basis and its Frobenius pullback.

Here are details for descending both tests to possibly nonnoetherian prism rings. The Breuil--Kisin prism and the perfect prism used above cover the final sheaf \cite[Ex.~2.6]{BSF}. On pulling a cover to a test, a finite projective representative $L$ becomes split in degree $i$. On the rank strata of $L^i$ put $m=\operatorname{rank} L^i-b_i$. The block map $d^{i-1}\oplus d^i$ has split rank $m$ upstairs by local minimal cancellation, since homotopy equivalent minimal finite free complexes over a local ring are termwise isomorphic by reduction. Thus its $(m+1)$-minors vanish downstairs by injectivity under completely faithful flat descent on the ring and on each weight. The $m$-minors generate the unit ideal. Indeed every maximal ideal contains $(p,I)$ and lifts by faithful flatness modulo that ideal. In the graded case a proper homogeneous ideal lies in a homogeneous maximal ideal, whose degree zero quotient is a field. Over such a maximal ideal of $A$ both $t,v$ must vanish, because their product vanishes and a surviving one would have no inverse of opposite weight. This gives exactly the homogeneous maximal ideals, and they lift too. Ranks of graded projective terms come from the base, as seen by homogeneous freeness over each local base at a maximal ideal and evaluation at $t=1$. The minors criterion gives local block elimination. Each differential has projective image and cokernel by taking summands, and the incoming image retracts also from the outgoing kernel. This proves splitting downstairs with arbitrary scalar change, without assuming ordinary flatness of the original cover.

The last test follows by the same reduction sequence over $\Z_\ell$ applied to $B_X$ and by the connected stalk comparison of Section~\ref{classical}. Its statement concerns the integral complex together with its tower. The reduction of a single group can differ from cohomology of a reduction. On a common split degree every comparison commutes with taking cohomology, by the actual scalar-change maps. Checking at all primes suffices on the arithmetic coefficient rings by localization.
\end{proof}

\subsection{Isolated freeness and the one-leg object}
Even if only crystalline degree $i$ is free, $Q_i$ is free. Indeed $Q_i/u$ injects into that crystalline group and has rank $b_i$ by the calculation at $(u)$. It is free over $\Z_p$. Nakayama gives a surjection $D_0^{b_i}\to Q_i$, an isomorphism since the kernel has rank zero in a free module. Use the standard cohomology crystal on the Breuil--Kisin nerve \cite[Constr.~3.8, Lemma 3.9]{GL}. The vertex maps are flat over the noetherian complete Breuil--Kisin ring, also after precomposition by its flat Frobenius, as checked there. Thus degree $i$ and its integral linearization descend to a vector crystal $P^i$ with the bounds of Section~\ref{legs}. Its lisse realization is degree $i$ of the integral tower \cite[Cor.~5.9]{GL}, using the prismatic Frobenius identified by \eqref{intsquare}. This is cohomology of the compatible integral complex. Finiteness at each level gives the Mittag--Leffler condition on geometric stalk cohomology. In the two-free range \cite[Thm.~14.6(ii)]{BMS} also excludes $p$-torsion in the next \'etale degree, so finite reduction computes that degree in the ordinary way. With only isolated freeness we make no such deduction. In particular the integral source specialization at $x=0$ is controlled by
\[
 0\to(\varphi^*Q_i)/x\to H^i_{\dR}(X_{\Z_p})
        \to(\varphi^*Q_{i+1})[x]\to0 .
\]
A free middle term alone does not exclude an index on the left.

For each characteristic $p$ affinoid perfectoid $\operatorname{Spa}(R',R'^+)$ with untilt over $\operatorname{Spd}\Z_p$, evaluate this crystal on the Witt prism $W(R'^+)$ with untilt ideal $\ker\theta$. Take the bundle on its adic space for the $(p,[\varpi])$ topology off $V([\varpi])$, for a pseudo-uniformizer $\varpi$ in $R'^+$. Its linearization is an isomorphism off the Cartier divisor of that untilt, with inverse poles bounded by $d$ and no other leg. These bundles and transitions are cartesian under change of test by the crystal construction \cite[Def.~3.1, Lemmas 3.2--3.3]{Dan}. This is the integral one-leg realization. In a split degree it is the restriction of the actual degree on every chart. Otherwise it is the realization of the descended cohomology crystal when the preceding isolated criterion applies. The derived diagram remains available in all cases.

\subsection{Arithmetic rigidity of the filtered period lift}\label{rigid}
We give a short argument at the arithmetic point. It separates the ambiguity of a marking over an algebraically closed field from the effect of arithmetic descent. On the pro-\'etale site of $Y_\eta$ put
\[
 B^+=\mathbb B^+_{\dR},\qquad J_0=\ker(B^+\to\widehat{\OO}),
 \qquad B_{\rm per}=\mathbb B_{\dR},\qquad
 R^+=\bigoplus_j J_0^{\max(j,0)}t^{-j}.
\]
Use the corrected pro-\'etale conventions of \cite{Sch,Scherr}. Locally $R^+=B^+[t,v]/(tv-\beta)$ for a generator $\beta$ of $J_0$. Let $J$ be the positive ideal locally generated by $v$.

\begin{theorem}\label{rigidity}
Consider triples consisting of a graded perfect sheaf $M$ over $R^+$, a graded perfect $D_H$ over $\Q_p[t]$ and an equivalence
\[
 M/J\simeq D_H\Lt_{\Q_p[t]}\widehat{\OO}[t].
\]
Projection to $D_H$ is a symmetric monoidal equivalence. In particular the specified closed marking has a contractible space of lifts to a graded isomorphism with $R^+\Lt_{\Q_p[t]}D_H$ respecting that marking.
\end{theorem}
\begin{proof}
The $n$th layer $J^n/J^{n+1}$ is $\widehat{\OO}(n)[t]$ generated in weight $n$. Its coefficient is $J_0^n/J_0^{n+1}$, identified by the logarithm of the Teichm\"uller lift of compatible roots of unity. For every $n>0$,
\[
 \RG(Y_{\eta,{\rm pro}\Et},\widehat{\OO}(n))=0
\]
by \cite[Prop.~6.16(ii)]{Sch} for the zero-dimensional torus. Here the structural de Rham period sheaf agrees with the ordinary period sheaf by \cite[Prop.~6.10]{Sch} in dimension zero, with correction (3) of \cite{Scherr}. On the point, the completed algebraic closure cover is the regular profinite Galois set, allowed by \cite[Prop.~3.5]{Sch} and correction (1) of \cite{Scherr}. On the pro-finite-\'etale basis the slice over this cover is the profinite-set site of the geometric point. Thus the perfectoid-base calculation applies there. The zero twist would have a nonzero first cohomology group.

In each weight $R^+$ is derived $J$-complete. Indeed in weight $j$ the tail is the tower of $J_0^{\max(j,0)}$ modulo $J_0^n$. First pass pro-\'etale locally to the completed algebraic closure
and take affinoid perfectoid refinements there. Over this perfectoid
field the positive period ring is complete, its generator regular and higher cohomology zero by \cite[Thm.~6.5]{Sch}. Take cones on powers and use surjectivity on sections of the quotient tower. The resulting statement passes locally to finite cones and summands of shifts, hence to graded perfects.

For two triples reduce the mapping complex between their first entries from level $n+1$ to $n$ for $J$. Its fibre is global graded Hom from the first reduction of the source to that of the target tensored with the $n$th layer. This follows by using the original source by adjunction and tensoring the layer with the perfect target. By the markings the fibre is
\[
 \RG\bigl(Y_{\eta,{\rm pro}\Et},
 (D_{H,1}^\vee\Lt_{\Q_p[t]} D_{H,2})_{-n}
 \otimes_{\Q_p}\widehat{\OO}(n)\bigr).
\]
The indicated weight is a finite perfect complex over $\Q_p$. Thus every fibre for $n\ge1$ vanishes. Completeness identifies full global graded Hom with Hom on the first reduction. Taking the pullback of mapping complexes defining the triples proves full faithfulness. Extension of scalars gives a symmetric monoidal section. This proves the theorem, including coherence on morphisms.
\end{proof}

Apply this result to \eqref{three} on the Witt prisms over the affinoid perfectoid basis and extend to the positive period ring. These are graded sheaf perfects. Indeed over the completed algebraic closure cover the ring map from the corresponding Fontaine chart evaluates every pulled-back perfect by the crystal property. Its finite projective representatives sheafify by the acyclicity just used, with their descent data. The marked closed value is the rational Hodge Rees complex by \eqref{three}. In degree $i$ put $D_i=H^i_{\dR}(X_{\Q_p})$. The rational filtration is strict by degeneration. Evaluating free shifts in Theorem~\ref{rigidity} and passing to this degree gives, in common de Rham coordinates over $B_{\rm per}$,
\begin{equation}\label{periodlattice}
 (M_t)^i=D_i\otimes B^+,\qquad
 (M_v)^i=\sum_j\Fil^jD_i\otimes J_0^{-j}.
\end{equation}
A weight $j$ generator is multiplied by $t^j$ on the first chart and $v^{-j}$ on the second, which gives precisely the factor $\beta^{-j}$. Equivalently the second open evaluates $t$ at a generator of $J_0$. The calculation in cohomology is valid because the rational Rees cohomology groups are graded free, so the scalar changes commute with cohomology. The lift statement would fail at the bare geometric point, where multiplication by $1+\beta$ already preserves the closed unit marking.

Here is the identification of the second lattice with the \'etale one in the vector case, including the shift. At $A=A_{\inf}(\OO_C)$ put $L=P^i_A$ and $T=(L\otimes_A W(C^\flat))^{\varphi=1}$. This is the actual integral stalk with Galois action by the Laurent equivalence and the cohomology calculation above. In the isolated case $D_0\to A$ is flat. Indeed modulo $p$ it is an injection from the discrete valuation ring $\F_p[[u]]$ into the tilt domain, hence flat, and $A$ is $p$-torsion-free and complete, so the complete flatness criterion over the noetherian base applies \cite[Rem.~4.31]{BMS}. Thus also in this case $L$ computes the cohomology on this test. The rational degree calculation can be made over $D_0$ at $(u-p)$, where $u-p$ maps to a uniformizer of $B^+_{\dR}(C)$.

Choose compatible primitive roots $\epsilon$, put $\mu=[\epsilon]-1$, $\xi=\mu/\varphi^{-1}\mu$. The ideal $I=(\xi)$ is the untilt leg. Apply \cite[Lemma 4.26]{BMS} to the shifted Breuil--Kisin--Fargues module $\varphi^*L$ with leg $\varphi(\xi)$. The fixed lattice is identified with $T$ by scalar Frobenius on Witt vectors. The comparison trivializes the shifted module over $A[1/\mu]$. Transport by $\varphi^{-1}$ to get
\[
 L[1/\varphi^{-1}\mu]\simeq T\otimes_{\Z_p} A[1/\varphi^{-1}\mu].
\]
Now $\theta(\varphi^{-1}\mu)=\zeta_p-1$ is invertible over $C$, also for $p=2$, so this extends to $B^+_{\dR}(C)$. Directly mapping $1/\mu$ there would be invalid. The comparison is Galois equivariant by its fixed-vector construction and the invariance of the localized ideal under changing compatible primitive roots. The derived fixed points defining $T$ are concentrated in degree zero. In the trivialized module over $W(C^\flat)$, $\varphi-1$ is surjective by Artin--Schreier over the algebraically closed tilt modulo $p$, followed by successive $p$-adic lifting. Thus the second lattice in \eqref{periodlattice} is $T\otimes B^+_{\dR}(C)$, and $\Phi$ identifies the first with its specified sublattice. Inverting the period gives the filtered de Rham comparison, with descent. The dual cyclotomic line $\Z_p(-1)$ has Hodge step $+1$ and crystalline eigenvalue $p$. Its source in \'etale coordinates is $t_{\rm F} B^+_{\dR}(C)$ for $t_{\rm F}=\log[\epsilon]$. The twist $\Z_p(1)$ has the inverse normalization.

Theorem~\ref{rigidity} concerns the marked graded period chart. Its vanishing input is the arithmetic period calculation of Scholze. The fixed-lattice input is the integral comparison of Bhatt--Morrow--Scholze. The proof gives uniqueness on mapping complexes once the closed marking and arithmetic descent are imposed. It provides no such uniqueness for unmarked geometric period isomorphisms.

\section{Three marked calculations}\label{examples}
All matrices act on coordinate columns. A basis change writes the new basis in the old one. We project \eqref{formula}, use the preceding comparisons, then evaluate its gauge on the Breuil--Kisin, crystalline and Witt prisms. In each example all Hodge and Betti groups are free and the de Rham groups are free with the indicated filtration. For curves the remaining top group is the trace line. Crystalline freeness follows from smooth lift comparison. Hence Proposition~\ref{split} applies in all degrees. Every finite level, including the coefficient two, comes from the same object. We compute enough transition data to test its markings, including units lost by passage to elementary divisors.

\subsection{Classical data}
The identity of $S$ gives the unit, with trivial generator in weight zero and all transitions the identity. A specified leg can have an invertible transition across it.

For $H^2(\Pj^1)$ use the ordered charts $z,z^{-1}$, with \v Cech differential second minus first. The function quotient vanishes, while in degree one the Laurent quotient leaves $dz/z$. This is weight one. Its period in the positive generator is $2\pi i$. Indeed with a radial cutoff $\rho$ increasing from zero to one, subtract the total differential of $(-\rho\,d\log z,(1-\rho)d\log z)$, giving the integral of $d\rho\wedge d\log z$. Conjugation acts by $-1$. The exponential sequence matches the twisted Kummer generator of $\OO(1)$, so the untwisted column is $\Z_\ell(-1)$ with geometric Frobenius $p$ away from $\ell$. Lifting $z\mapsto z^p$ computes crystalline $p$, including at two.

Now take the smooth projective Weierstrass curve
\[
 E_0:\quad y^2=x^3-x,\qquad S=\Spec\Z[1/2].
\]
Its discriminant is $64$. Write $\omega=dx/(2y)$, $\eta=x\omega$ and use $z=-x/y$ at infinity. Represent $\eta$ on the other chart $Y\ne0$ by $-\omega/x$, with transition $-y/x=1/z$ since $d(-y/x)=-(x+1/x)\omega$. The class of $1/z$ generates $H^1(\OO)$. Indeed $-Z/Y$ begins with $z^3$ by the equation with unit linear coefficient in that variable. On the complement of infinity the functions $x^j,x^j y$ have unit leading terms at all pole orders at least two and no linear combination has just a simple pole. This principal parts calculation persists after scalar change. The invariant differential trivializes $\Omega^1$. Its line is $\Fil^1$, and the lift of $1/z$ gives the claimed de Rham basis $(\omega,\eta)$.

Let $i=\sqrt{-1}$ with positive imaginary part and $\tau(x,y)=(-x,iy)$. Take the real oval $x\ge1$ oriented with $z$ increasing at infinity, followed by its $\tau$-image. They meet once with oriented tangents $1,i$, giving a basis of homology. In dual coordinates
\[
 J=\tau^*=\mat{0}{1}{-1}{0},\quad c^*=\diag(1,-1),\quad
 P_\infty=\mat{\Omega}{H}{i\Omega}{-iH}.
\]
Here $P_\infty$ sends forms to Betti coordinates. With the regular second representative of $\eta$ near infinity,
\[
 \Omega=\int_1^\infty\frac{dx}{\sqrt{x^3-x}},\qquad
 H=-\int_1^\infty\frac{dx}{x\sqrt{x^3-x}} .
\]
Substitution $s=x^{-2}$ gives half the beta integrals of parameters $(1/4,1/2)$ and $(3/4,1/2)$ with the second negated. The gamma recurrence gives $\Omega H=-\pi$. Thus $\det P_\infty=2\pi i$, $c^*\overline{P_\infty}=P_\infty$ and $JP_\infty=P_\infty\diag(i,-i)$.

\subsection{Frobenius and a marked unit}
Let $\Pi$ be the power endomorphism on the special fibre and $a_p=p+1-\#E_0(\F_p)$. We use the determinant, trace and endomorphism equation for elliptic curves \cite[V, Prop.~2.3 and Thm.~2.3.1]{Sil}. Pullback on $H^1$ is additive in group maps by the two restrictions of the addition map and K\"unneth. On the lisse side choose a specialization path compatible with the chosen embedding of $i$.

For $p\equiv1\bmod4$ choose $i_p$ the local image. On a rational auxiliary Tate module $\Pi$ commutes with the nonscalar $\tau$. Its centralizer is spanned by $1,\tau$. The expression $\Pi=c+d\tau$ has $2c=a_p$ and $-2d=\operatorname{tr}(\tau\Pi)$, with $c^2+d^2=p$. Squares modulo four force $c,d$ integral. The degree of the difference is zero, proving equality as endomorphisms. The differential gives $c+di_p\equiv0\bmod p$. Set $U=c-di_p$. The matrix on the transported \'etale basis is $c+dJ$ even at $\ell=2$, and on crystalline cohomology in the lift coordinates it is
\[
 F_s=\diag(p/U,U).
\]
At five, counting gives eight points. For $i_5\equiv2\bmod5$ we get $c=-1,d=-2$. Lifting gives $i_5\equiv182$ and $U\equiv363\bmod625$. These are ordinary slopes zero and one.

For $p\equiv3\bmod4$ pairing $x,-x$ gives $a_p=0$. Thus $\Pi^2=-p$ and $\tau\Pi=-\Pi\tau$ after quadratic extension. Use the \emph{linear extension} of $\Pi^*$ in this relation, keeping semilinear absolute Frobenius separate. The resulting crystalline matrix is off diagonal. Reduction kills the differential and the determinant is $p$, hence
\[
 F_i=\mat{0}{U}{-p/U}{0},\qquad U\in\Z_p^\times .
\]
Both slopes are $1/2$, including at three. At every $\ell\ne p$ the operator $G=(1+\Pi^*)/2$ is integral, at two because all two-torsion is rational. It is nonscalar modulo two by trace one, and nonscalar at odd $\ell\ne p$ by anticommutation and invertibility of $\Pi^*$. On the crystalline lattice $F_i$ has nonzero nilpotent reduction. Thus a cyclic basis $v,Gv$ exists in each case, with $v=\eta$ on the crystalline side. The common matrix of power Frobenius is
\[
 \mat{-1}{-(p+1)/2}{2}{1}.
\]
It does not preserve the marking of $\tau$ simultaneously. Any rational matrix anticommuting with the displayed $J$ has square $(a^2+b^2)1$, which cannot be $-p$.

For the actual inert unit put $b_j=4^{-j}\binom{2j}{j}$, $n=(p^{2r}-1)/4$, $k=(p^{2r-1}-3)/4$, $r\ge1$. Then
\begin{equation}\label{unitcong}
 U b_n\equiv-p b_k\bmod p^{2r},\qquad v_p(b_n)=r .
\end{equation}
Pull back along $(z:-h:z^3)$ on $h^2=1-z^4$, $h\ne0$. The two forms are $dz/h,-z^2dz/h$. Lift $z\mapsto z^p$ modulo $p^{2r}$ by the unique \'etale lift of $h^p$. On the formal branch $h(0)=1$ it is the binomial branch for $1-z^{4p}$. In the affine lift comparison the pullback of the second form and $U$ times the first differ by an exact differential, by naturality for this lift. Indeed the de Rham section factors through the prismatization of the reduction as in Section~\ref{degrees}, so restriction of $F$ is pullback by the lifted map on de Rham cochains. At $z^{p^{2r}-1}dz$ the exact contribution vanishes modulo $p^{2r}$. This proves the congruence. For $a\le 2r$ the remainders of $n$ modulo $p^a$ are $(3p^a-1)/4$ for odd $a$ and $(p^a-1)/4$ for even $a$. The factorial valuation formula therefore counts exactly $r$ carries on doubling. At $p=3,r=6$ multiply by $4^n$ and divide by $3^6$. The two coefficients modulo $729$ give $214U+545\equiv0$, hence $U\equiv178\bmod729$.

\subsection{Integral lifts and transition matrices}
Return to $D_0$ and $x=u-p$. In bases lifting the marked crystalline bases at zero the linearizations $A(u)$ for the unit, line, split and inert examples are respectively
\begin{equation}\label{matrices}
 1,\qquad p-u,\qquad
 \diag((p-u)/U,U),\qquad
 \mat{0}{U}{-(p-u)/U}{0}.
\end{equation}
For the line invertibility off the prime $x$ and specialization at zero determine the entry up to $1+uD_0$. Absorb the latter factor by the convergent product of all its Frobenius iterates. For the elliptic curve split into the two eigenlines of $\tau^*$ after unramified extension if necessary. Negation acts by $-1$ since its positive projector vanishes at zero and two is invertible. The eigenvalues on the unpulled crystal are $\pm\sigma^{-1}i_p$, using scalar Frobenius in the crystalline comparison. At inert primes conjugation negates both operator and root, so the projectors descend. The linearization preserves or exchanges the lines respectively. Each nonzero entry has the same unit ambiguity by the prime and its specialization. In the exchanged case for column factors $\alpha,\beta$ the changes satisfy $\nu=\alpha\varphi(\lambda)$, $\lambda=\beta\varphi(\nu)$. Iteration contracts on series with constant term one in the $u$-adic topology. This proves \eqref{matrices} in normalized bases. Both elliptic determinants are $p-u$.

We compute the actual source marking at the leg. Put $l_j=(1-p^{p^j-1})^{-1}$ for $j\ge1$ and let $l,l_e,l_o$ be the products over all, even and odd such indices. The changes from the pulled-back basis at $u=p$ to the given algebraic basis are respectively
\begin{equation}\label{units}
 1,\qquad l,\qquad\diag(l,1),\qquad\diag(l_e,l_o).
\end{equation}
In particular the first factor at two for the line is $-1$. To prove the formula use the auxiliary crystalline prism
\[
 D'=\left(\bigoplus_{n\ge0}\Z_p\,T^n/(p^n n!)\right)^\wedge_p,
 \qquad \varphi(T)=T^p .
\]
It is $p$-torsion-free. Both the $p$th power and Frobenius of each positive basis monomial are divisible by $p$, by the multinomial coefficient and substitution respectively. Hence the indicated lift defines the prism. It receives $D_0$ by $u\mapsto T$ and the constant crystalline prism. Indeed $T/p$ is nilpotent modulo $p$, so $T-p$ generates $(p)$. Let $L(T)$ be the change from the former basis to the constant one. The crystal condition gives
\[
 L(0)=1,\qquad L(T)A(T)=A(0)\varphi(L(T)).
\]
These equations determine $L$ over $\Q_p[[T]]$ recursively since $A(0)$ is rationally invertible. In \eqref{units} replace $l_j$ by $(1-T^{p^{j-1}}/p)^{-1}$. The products converge in $D'$ by the same divisibility and solve the equation. In the inert case conjugation by the constant matrix switches the positions for each successive step. Evaluation $T=p^p$ is integral since $n(p-1)\ge v_p(n!)$.

We make explicit the normalization of the following comparison. On a crystalline prism $(D,(p))$ the chosen Frobenius lift reduces to absolute Frobenius on $D/p$. Its map on the cone of sections is therefore pullback along that special-fibre map, using the source twist of Section~\ref{degrees}. By naturality of the de Rham section, a lift of this map on the chart computes the same pullback after de Rham evaluation. In particular the comparison below uses the Frobenius already fixed on the sections, also at two.

To identify this evaluation with the marking, the cofree delta lift of $D'\to\Z_p$ at $T=p^p$ maps $T$ to $[p^p]$ in $W(\Z_p)$. The two bases compare along the span from $D_0$ and the constant prism to this Witt prism followed by zeroth coordinate. This is the closed specialization of \eqref{ree}. To check it, extend to $\OO_C$ using $u\mapsto a=[p^\flat]$. On this perfectoid test the unfiltered ordinary point is the Witt lift of $\theta\varphi$ on $A_{\inf}$, namely Witt Frobenius after the delta coaction and projection to $W(\OO_C)$. The assertion follows by the zeroth coordinate and the cofree property, and the ideal maps into $pW(\OO_C)$ by the Frobenius--Verschiebung identity. On $u$ this gives $[p^p]$, on constants the constant prism map. This proves equality on the free degrees by faithful flatness of $\OO_C/\Z_p$. In particular no arbitrary choice of a unit after localization has entered the marking. More explicitly the cofree lift $\kappa_\theta$ of $\theta$ satisfies $F_W\kappa_\theta=\kappa_{\theta\varphi}$ by \cite[6.2.6 and 6.7.2]{GM}. The compatible Witt rings over $\OO_C/p^a$ have limit $W(\OO_C)$, where $p$ is regular by the ghost map. Consequently the identification of the divisor with $(p)$ has no ambiguity from a unit fixing the multiplier $p$. This reasoning also applies at two.

Finally change the compatible roots, writing $a,b$ for the two Teichm\"uller values. Set
\[
 r_j=\varphi^j((p-a)/(p-b))\quad(j\ge0)
\]
and write $R,R_e,R_o$ for the products over all, even and odd indices, this time including zero. The matrix expressing the $b$ basis in the $a$ basis is
\[
 T_{ab}=1,\qquad R,\qquad\diag(R,1),\qquad\diag(R_o,R_e)
\]
in the same four cases. The ratio is a unit with image one in the residue Witt ring by cancellation there. Its Frobenius iterates tend to one in the weak topology by inspecting finitely many Witt coordinates at a time. The actual change is diagonal in the elliptic cases by the projectors and reduces to the identity at the residue Witt prism. Iterating
$T_{ab}A(b)=A(a)\varphi(T_{ab})$ gives exactly these products. In particular $T_{ab}T_{bc}=T_{ac}$ and the Galois matrix is $T_{a,ga}$.

An integral \'etale basis can be given by a matrix $Y$ expressing the target basis in fixed coordinates, so $\varphi Y=YA(a)$. For the unit take one. For the line solve $\varphi z=(p-a)z$ and at split primes solve the two diagonal equations. For any unit coefficient choose a unit solution by solving modulo $p$ in the algebraically closed tilt field and lifting successive errors with the monic additive polynomial $X^p-\bar q X$. Its roots are integral for integral right side. For $p-a$ times a unit first extract $m=\varphi^{-1}\mu$ since $\varphi m/m$ generates the same ideal. At inert primes take $\varphi^2 z=-(p-a)z$ with nonzero initial reduction by the same argument with $p^2$, put $w=\varphi z/U$ and choose $i_p^2=-1$ in $W(\F_{p^2})$. Then
\[
 Y=\mat{w}{z}{-i_pw}{i_pz}.
\]
Its determinant satisfies the line equation and is nonzero modulo $p$. Its ratio to the scalar solution is a fixed unit of $W(C^\flat)$, hence in $\Z_p^\times$. This proves invertibility over $A_{\inf}[1/m]$ and gives an actual integral fixed basis over the Witt field ring. In these coordinates the Galois action has matrix $Y T_{a,ga}(gY)^{-1}$. Over $B^+_{\dR}(C)$ the image of the source in these coordinates is $YA(a)$ applied to the free source lattice. Its closed basis change is \eqref{units}, and its full filtered period lift is the one of Theorem~\ref{rigidity}. This computes the changes of charts on the global restrictions. At the deleted geometric prime two for $E_0$ the two-adic tower and the finite Betti comparisons remain, with no good reduction gauge imposed.

\section{Division of a finite-cover class}\label{division}
Here is an arithmetic application to maps between the objects of the construction. It detects a difference between a completed column and the collection of its individual reductions. We compute the full kernel of all vertex projections and measure how deleting a geometric prime can change divisibility. A proof using just dimensions or Frobenius polynomials could not test the maps involved.

\subsection{A detection lemma}
Let $p\mid N$. Thus $p$ is inverted geometrically, while its coefficient column is present. Let $T\to S$ be connected finite \'etale, with group inclusion $U\subset G=\pi_1(S)$ after a choice of point. Put $A_T=C(T)$ for the function object \eqref{formula}, and
\[
 L_S=\Hom_{\SL(S)}(\unit,A_T[2]),\qquad
 D_U=\Hom_{\rm cont}(U,\Q_p/\Z_p)
\]
where $\Hom$ denotes the group of homotopy classes. Also allow the generic version, taking the filtered colimit of the mapping groups as the geometric open shrinks, with $T$ restricted, and $U$ the absolute Galois group of its function field. The coefficient axis stays full. For a group $D$ write $D_{\rm div}$ for its largest divisible subgroup.

\begin{theorem}\label{detect}
There is a natural homomorphism $z:D_U\to L_S[p^\infty]$ represented by finite covers and connecting maps. It induces an isomorphism
\[
 D_U/(D_U)_{\rm div}\iso L_S[p^\infty].
\]
In particular every $p$-primary torsion class is represented by a finite cyclic diagram and this torsion group is reduced.
For $\lambda\in D_U$, $z(\lambda)$ belongs to $p^a L_S$ exactly when $\lambda\in p^aD_U$. It admits compatible successive $p$-divisions exactly when $\lambda$ lifts continuously to the additive group $\Q_p$. Both tests concern all arrows in the ambient category.
\end{theorem}
\begin{proof}
First construct the required exact functor on finite actions. For a finite free integral lattice with action through a finite quotient of $G$, choose its splitting torsor $S'\to S$. Over it use copies of the unit with the given integer matrices as descent data. On the filtered vertex this is ordinary finite \'etale descent on $S'[t]$, with constant weight zero. On a finite column use the corresponding locally constant lattice and its reductions. On Betti use the action on the complex point fibre restricted to conjugation. The finite and complex comparison maps are the identifications after splitting. At a retained diagonal $q$, $\widehat S'_q\to Y_q$ is finite \'etale, in particular a quasisyntomic cover. Apply gauge descent \cite[3.2.10, 3.3.8]{MM}. On the filtered and Laurent restrictions the unit and the matrices pull back to the same unit and matrices. These identifications descend since the filtered line over the unramified base changes by ordinary \'etale extension and the analytic points by finite \'etale extension. For the former assertion the relative differentials vanish and the divided power atlas pulls back uniquely by \'etaleness. Equivalently compute the incidence on the entire splitting nerve. All the paths there are induced by identities of the split maps. Refinement gives the same construction under inflation.

For a permutation lattice the object is indeed \eqref{formula} for the finite cover. This follows at the classical vertices by finite \'etale base change and the vanishing just used. At the gauge one may check the pullback of the comparison by evaluation at the points of the split cover. The resulting map to the sum of units is an equivalence on the prismatic and closed charts by the finite disjoint union calculation. More explicitly pull back further to a perfectoid cover as in Section~\ref{legs}. On the initial prism the relative sections in \eqref{ptest} are the product of copies of that prism, and the filtered sections split likewise. The cone on its graded chart has zero closed reduction and vanishes in low weights by the zero $t$-open and stabilization. Positive multiplication is then invertible and forces the cone to vanish. As \eqref{ree} is an isomorphism on that perfectoid cover, descent proves the claim. These evaluation maps match the incidences by construction, so pullback of functions, deck transformations and fibrewise sums are the stated maps in $\SL$.

Exactness on lattices follows after splitting since short exact sequences are then split over $\Z$. Equivalently tensor bounded complexes of finite free groups with the unit on the splitting nerve and use the induced action on the complex. This kills acyclic complexes and gives an exact functor on the bounded derived category of lattices with its exact structure. In degree two, maps out of the trivial lattice at a finite quotient are group cohomology by the free bar resolution, whose syzygies are free over $\Z$. Taking the colimit over finite quotients computes continuous cochains for discrete coefficients by compactness. For the permutation lattice $\Z^{G/U}$ Shapiro and rational averaging give
\[
 H^2(G,\Z^{G/U})=H^2(U,\Z)=H^1(U,\Q/\Z).
\]
Restrict to the $p$-part and apply the functor. In the generic case each finite diagram spreads to some smaller open. This defines $z$.

For a character of order $n=p^b$ let $T'\to T$ correspond to its kernel, set $B=A_{T'}$, and take a cyclic generator $\gamma$ acting by the shift corresponding to $1\bmod n$. Use
\begin{equation}\label{coverclass}
 0\to A_T\to B\xrightarrow{\gamma-1}B
    \xrightarrow{\mathrm{sum}}A_T\to0
\end{equation}
and precompose the resulting two-extension with the inclusion of constant functions $\unit\to A_T$. To fix the sign, on a fibre let the shift move the delta function at zero to that at one. On the sum-zero lattice $(\gamma-1)y\mapsto\mathrm{sum}(y)\bmod n$ pulls back the integral coefficient extension to the first short exact sequence. In the second, shifting a lift of one by $k$ gives $k\bmod n$ under this functional by telescoping. This gives precisely the connecting class of the character, with $1\bmod n$ sent to $1/n$.

For necessity project an arbitrary arrow to the $p$ column. By the equivalence of maps into a finite pushforward with maps upstairs this lands in $H^2(K)$ for
\[
 K=\invlim_n \RG(T_{\Et},\Z/p^n).
\]
In the generic case restrict every column first to the field, obtaining the same expression at the field, without interchanging the two limits. We only need torsion in this group. The cone of $p^b$ on $K$ computes $\RG(T,\Z/p^b)$, since on the finite coefficient systems the extra kernel terms have pro-zero transition maps. Equivalently this follows by applying sections to the derived coefficient triangle. Hence
\[
 H^2(K)[p^\infty]\simeq
 \coker\bigl(H^1(K)[1/p]\to H^1(T,\Q_p/\Z_p)\bigr)
   = D_U/(D_U)_{\rm div}.
\]
In detail take the colimit of the multiplication triangles, using transition multiplication by $p$ on $\Z/p^b$. The degree-one groups at finite levels classify finite constant torsors and $H^0$ has surjective transitions, so $H^1(K)=\Hom_{\rm cont}(U,\Z_p)$. The cokernel divides out exactly the characters with additive $\Q_p$-lift, since the image of a compact group is bounded. Such a lift gives compatible divisions. Conversely compatible divisions give a continuous lift via $\invlim_{\times p}\Q_p/\Z_p=\Q_p$, with the coordinates given by reduction of $p^{-n}x$. Their chain generates a divisible subgroup. This argument needs no assertion about the full higher cohomology of the fundamental group.

On \eqref{coverclass} projection is the same Bockstein by the fibre calculation and exactness. To see that it detects the \emph{entire} primary torsion, first work over a fixed integer open. Write $M$ for the mapping complex from $\unit$ to $A_T$ and $R'$ for the complex after dropping the $p$ column and its incident edges. The only incident edge is the finite Betti comparison at $p$, since $p$ has been deleted geometrically. With $V=\Z^{T(\C)}$ the permutation lattice, the graph formula reads
\[
 M\simeq R'\times_P K,\qquad
 P=\invlim_n\RG(C_2,V/p^n).
\]
Reduction by $p^b$ on these mapping complexes commutes with all limits by the cone formula. In $R'$ every entry except the Betti vertex has $p$ invertible. In particular this holds on the filtered ring because of the geometric deletion, and at all retained gauges because they are at other primes. Thus $R'/p^b\to P/p^b$ is an equivalence. Indeed it is the comparison
\[
 \RG(C_2,V)/p^b\to\RG(C_2,V/p^b)
\]
by the same pro-zero kernel argument, and the edge is the actual reduction on the complex point. Hence $M/p^b\to K/p^b$ is an equivalence. Moreover $H^1(P)=0$, since $P=\RG(C_2,V\otimes\Z_p)$ and the permutation summands reduce by Shapiro to continuous additive maps from finite groups to $\Z_p$. This includes $p=2$ and uses no averaging. Consequently $H^1(M)\to H^1(K)$ is onto, by lifting a column class with zero in $H^1(R')$. The two multiplication triangles give
\[
 H^2(M)[p^b]\iso H^2(K)[p^b]
\]
as cokernels in degree one. This proves the isomorphism for a fixed open.

For the generic version take filtered colimits, which commute with $p^b$-kernels. Every finite character spreads to some open. A character admitting a continuous lift to $\Q_p$ has such a lift on an open since an additive character kills inertia outside $p$. Indeed by local reciprocity its abelian inertia image is a quotient of the local units, with finite residue quotient and pro-residue-characteristic kernel, and $\Q_p$ is torsion-free with compact subgroups pro-$p$. This also handles real inertia, which is finite. Thus the subgroup of liftable characters passes to the colimit exactly. The same Bockstein calculation over the field identifies the resulting torsion via restriction to the field column.

Finally the quotient by the divisible subgroup has no nonzero divisible subgroup, since a divisible subgroup splits as an abelian group. Every $p$-power division of a $p$-primary torsion element is itself $p$-primary torsion. A division modulo the divisible subgroup lifts by correcting the error inside that subgroup. This proves both tests.
\end{proof}

\begin{corollary}
For two finite \'etale schemes $T_1,T_2$ over this open, the $p$-primary torsion of $\Hom_{\SL(S)}(A_{T_1},A_{T_2}[2])$ is the direct sum of the preceding character quotients over the connected components of $T_1\times_S T_2$. Generically this computes the entire torsion by summing over all primes.
\end{corollary}
\begin{proof}
The delta functions pair orthonormally after splitting, so evaluation by summation identifies each permutation object with its dual over $\Z$. The tensor product is the function object of the product by the same descent, with compatibility on all edges. Move the dual across Hom and apply Theorem~\ref{detect} componentwise. For each prime the generic colimit has cofinally many opens inverting it. Now use primary decomposition of torsion groups.
\end{proof}

\subsection{Retaining the diagonal}\label{retained}
We now change the hypothesis on the open. Keep $T\to S$ finite \'etale and connected but take $p\nmid N$. Use the same notation $D_U,L_S$ and the same construction of $z$ by finite covers. Write $F$ for the function field of $T$, and $S'=S[1/p]$, $T'=T[1/p]$, $U'=\pi_1(T')$. In this subsection $T'$ denotes this restriction.

\begin{theorem}\label{retainedtheorem}
For a retained prime $p$ the finite diagram map gives
\[
 D_U\iso L_S[p^\infty].
\]
Under this identification deletion of $p$ is the inclusion of characters in $D_{U'}$ followed by the quotient by $(D_{U'})_{\rm div}$. In particular the kernel consists precisely of the characters of $T$ that lift additively after allowing ramification over $p$.
\end{theorem}

\begin{proof}
Let $M$ be the integral mapping complex as in the preceding proof. For $\Lambda=\Z/p^b$ we claim that the actual projection induces
\begin{equation}\label{degreeone}
 H^1(M/p^b)\iso H^1_{\Et}(T,\Lambda)
       \subset H^1_{\Et}(T',\Lambda),
\end{equation}
where the map into the last group uses the $p$ column. The real comparison cancels the Betti vertex under reduction as before, including at two. The other finite columns, complex edge and gauges at primes other than $p$ disappear. This time the filtered vertex remains. Its maps from the unit are $\Gamma(T,\OO_T)$ in degree zero since the finite \'etale de Rham complex has no positive forms and the weight is zero. On the filtered overlap this map is completion, an equivalence modulo $p^b$. Thus the filtered vertex and this overlap cancel as well.

It remains to compute the $p$ gauge and the map from it to the analytic comparison. Write $R_v=\OO_{F_v}$ for $v\mid p$, unramified over $\Z_p$. By adjunction, maps from the unit into the gauge of $T$ are the product of sections of the syntomic structure sheaf on the formal $R_v$. For clarity we verify the weight zero comparison. Over a $p$-flat quasiregular semiperfectoid test $B'$ in the unramified splitting computation, sections on its syntomic stack are
\[
 \operatorname{fib}(\varphi-1:\prism_{B'}\to\prism_{B'}).
\]
Indeed take the equalizer for the two opens. The Nygaard ring in weight zero is the initial prism, by the presentation in Section~\ref{legs}, with restrictions identity and Frobenius. This is the complex of \cite[Constr.~7.4.1, Ex.~7.4.3]{BL} in twist zero. Descend along the ring of integers of the completed algebraic closure of $F_v$ and its completed nerve as in Section~\ref{legs}, using \cite[3.2.10, 3.3.8]{MM} and \cite[Prop.~7.4.7]{BL}, which gives $p$-complete faithfully flat descent. Thus the formal sections compute the formal syntomic complex of that reference. By \cite[Rem.~8.4.4, Prop.~8.4.13]{BL} this agrees with ordinary $\Z_p$ \'etale cohomology of $\Spec R_v$. Indeed the discrepancy with the scheme version is the fibre of the generic restriction to the completion, which vanishes since $R_v$ is already complete. For the constant finite sheaf the scheme sections agree with residue field sections. This follows from exactness of sections at a strictly henselian closed point and residue Galois descent. Take the inverse limit.

Modulo $p^b$ this gives the cohomology of the residue field with coefficients $\Lambda$. In degrees zero and one the groups are both cyclic of order $p^b$ and higher groups vanish, by the finite field calculation. The map to the local field is the unit map in degree zero. For degree one take the unramified cyclic extension of degree $p^b$ with group $H$ and the associated finite \'etale cover of the integer ring. On the gauge and on the analytic point the section complexes upstairs have no negative cohomology and degree zero is $\Lambda$ with trivial action. The low-degree exact sequences for descent therefore give injections from $H^1(H,\Lambda)$ into degree one on the respective bases. These injections commute with the Laurent comparison by naturality on the splitting nerve, since the unit maps to the unit. On the analytic side the injection is inflation, with image all unramified characters. On the gauge side the source already has $p^b$ elements, hence exhausts degree one. This verifies the actual map.

Consequently $M/p^b$ is computed by the pullback of the $T'$ column and the retained local gauge terms over the product of the field comparison terms. In degree zero the gauge terms surject onto the latter. In degree one the preceding injectivity identifies the pullback group with exactly the characters of $T'$ unramified at all $v\mid p$. By normalization of a regular arithmetic curve in a finite extension these are the characters of $T$. This proves \eqref{degreeone} with the stated map. It requires no excision theorem in higher degrees.

The image of $H^1(M)$ in \eqref{degreeone} vanishes. Any such class supplies compatible lifts for all exponents, thus an additive $\Z_p$-character of $\pi_1(T)$. It is unramified over $p$ and kills inertia elsewhere by the local unit argument. It factors through a finite class group, so vanishes. The multiplication triangle now identifies $H^2(M)[p^b]$ with the group in \eqref{degreeone}. The identification is by $z$ because the finite cyclic two-extension computes the Bockstein. More explicitly the additive cocycle one step before the connecting map restricts on the column to the character by the sum-zero calculation in \eqref{coverclass}, and that restriction detects degree one by \eqref{degreeone}. Passing to all $b$ proves the isomorphism. Restricting the finite diagram to $S'$ gives the deletion formula by Theorem~\ref{detect}.
\end{proof}

\begin{example}\label{ghost}
There is a nonzero map of order three which becomes zero on every vertex of the diagram. Take $S=\Spec\Z[1/23]$, $F=\Q(\sqrt{-23})$, $T=\Spec\OO_F[1/23]$, $p=3$ and $w=(1+\sqrt{-23})/2$, so $w^2-w+6=0$. Both two and three split in $F$. Let $\mathfrak a=(2,1+w)$ and $\alpha=1+w$. Then $\mathfrak a^3=(\alpha)$ by its norm eight and the two reductions at two. There is no element of norm two by the norm form $x^2+xy+6y^2$. The ideal class group has order three. Indeed the Minkowski bound \cite[Thm.~4.3]{ANT} $2\sqrt{23}/\pi<4$ leaves only primes over two or three, and $(w)$ relates the classes above two and three by its norm six. The two conjugate classes at each split prime are inverses. Since the only deleted finite place has residue cardinality $23$ and $3\nmid22$, all $3$-primary characters of $T$ are unramified everywhere. Thus $D_U$ is cyclic of order three.

Choose the embedding in $\Q_3$ with $w\equiv6\bmod9$, obtained by Hensel lifting the root zero modulo three. For a unit at this place put $b(x)=\log(x)/3$, using this embedding. Then $b(\alpha)\equiv2\bmod3$. Define an additive character on ideals prime to three by giving the value $3b(x)$ on a principal ideal $(x)$ and $b(\alpha)$ on $\mathfrak a$. Units are signs and the only relation needed modulo principal ideals is the displayed cube relation. This defines a homomorphism to $\Z_3$. Each finite reduction factors through a ray group, since the logarithm is continuous at one. By class field theory it gives a continuous character $\chi$ after inverting three. Its reduction modulo three kills principal ideals and generates the unramified character group. Write $\lambda$ for this reduction as a character into $\Q_3/\Z_3$ via $1\mapsto1/3$. The lift $\chi/3$ shows that $z(\lambda)$ disappears after deleting three. By Theorem~\ref{retainedtheorem} this map generates the entire $3$-primary subgroup on the original open.

The $3$ column already lives on the punctured open, so its projection is zero. The gauge at three has zero second cohomology by the weight zero computation. At other coefficient primes multiplication by three is invertible. The filtered mapping complex is in degree zero and the real permutation term has no odd primary second cohomology. This accounts for every vertex. In the mapping fibre of Section~\ref{site}, the nonzero class thus comes from a compatibility homotopy on the overlaps. Since the group has no element of order nine, the map remains nonzero on reducing the mapping complex modulo three by the multiplication triangle, with all its vertex images still zero. Even the full integral vertex projections together are not faithful on the homotopy category.
\end{example}

\par\noindent\textit{What the example tests.}
A homotopy fibre can have a nonzero class that projects to zero on every vertex, simply by the exact sequence of the fibre. The arithmetic question in Example~\ref{ghost} is whether a specific character supplies such a class in this diagram. The lift on the punctured open explains one vanishing. The retained-prime calculation establishes nonvanishing globally and excludes a further division by three. This last step is what lets the class survive reduction of the mapping complex.
\par

\subsection{The kernel of all vertex projections}
There is a second way to see the last example. It gives the whole kernel, including maps of infinite order. Write $J_S$ for the kernel of
\[
 L_S\longrightarrow\prod_W
    \Hom_W(\unit_W,A_{T,W}[2])
\]
over the vertices $W$ in Section~\ref{site}. Let $J_F$ be the analogous kernel after taking the filtered colimit of this arrow over geometric opens. Here one takes the product \emph{before} the colimit on the right. In particular a common open must witness vanishing.

For a finite prime $p$ let $I_p$ be the pro-$p$ completion of $\prod_{v\mid p}\OO_{F_v}^{\times}$ and $X_p$ the Galois group of the maximal abelian pro-$p$ extension of $F$ unramified outside $p$, with real places required to split. For a finitely generated $\Z_p$-module $H$ write $H_{\rm fr}=H/H_{\rm tors}$ and $H^*=\Hom_{\Z_p}(H,\Z_p)$. Define
\[
 d_p:I_{p,{\rm fr}}\to X_{p,{\rm fr}},\qquad
 J_p=\coker(d_p^*),\qquad r_p=\dim_{\Q_p}\ker(d_p\otimes\Q_p),
\]
where $d_p$ is reciprocity on units modulo torsion. Denote by $\mathcal E$ the ordinary unit group of $\OO_F$.

\begin{theorem}\label{allkernel}
There are natural identifications
\[
 J_S=\prod_{p\nmid N}J_p,\qquad
 J_F=\left(\prod_p J_p\right)/\left(\bigoplus_p J_p\right).
\]
More precisely, there is a canonical exact sequence
\[
 0\to\Hom(\coker d_p,\Q_p/\Z_p)\to J_p
       \to(\ker d_p)^*\to0.
\]
The integer $r_p$ is the dimension of the span of the simultaneous local logarithms of $\mathcal E$. The first group in the sequence is finite and zero for primes not dividing the class number. The group $J_F$ is uniquely divisible. It is zero if $\mathcal E$ is finite and has $\Q$-dimension the cardinality of the continuum otherwise.
\end{theorem}

\begin{proof}
In the mapping fibre, $J_S$ is the cokernel on first cohomology from vertices to edges. Products of complexes of abelian groups have componentwise cohomology. The filtered edges have sections in degree zero, the complex edge has no higher cohomology by averaging, and the finite Betti edges have zero first cohomology by the permutation calculation in Theorem~\ref{detect}. Thus only the local field edges at retained primes matter. The source of their maps is independent prime by prime.

At $p$ the two images come from $H^1_{\Et}(T[1/p],\Z_p)$ and the unramified local characters of the gauge. The latter assertion follows by passage to the limit in the proof of Theorem~\ref{retainedtheorem}, since degree zero has surjective transitions. Modulo the unramified characters, the field groups are $I_p^*$ by local reciprocity. Indeed an additive character of the units extends by giving value zero to a uniformizer. Global additive characters kill inertia at every other finite place and at infinity, so the remaining restriction is exactly $X_p^*\to I_p^*$. The reverse inclusion here follows because every finite layer of the indicated extension is unramified on $T[1/p]$. This proves the product formula and identifies deletion of a geometric prime with dropping its factor. Exactness of filtered colimits now gives the quotient formula.

The arithmetic input is the ordinary ray sequence
\[
 \mathcal E\otimes\Z_p\to I_p\to X_p\to
      \operatorname{Cl}(F)[p^\infty]\to0 .
\]
See \cite[Ch.~V]{CFT} and compare \cite[Eq.~(1)]{PV}. Take the $p$-parts of the ray sequences with finite modulus supported over $p$, and then the limit. The closure of the units is the image of their pro-$p$ completion by compactness. Keeping the ordinary class group removes real signs, as required also at two. This proves finite generation and the assertion about the cokernel of $d_p$. After tensoring with $\Q_p$ the local logarithms identify the unit spaces with the local fields, giving the dimension assertion. No injectivity of the global logarithm map is assumed.

Put $B_p=\operatorname{im} d_p$. Restriction from $(I_{p,{\rm fr}})^*$ onto $(\ker d_p)^*$ is surjective since $B_p$ is free. Its kernel is $B_p^*$. The quotient of $B_p^*$ by $(X_{p,{\rm fr}})^*$ is canonically the dual of $\coker d_p$ into $\Q_p/\Z_p$, by unique rational extension of a linear functional and reduction modulo $\Z_p$. Conversely lift the values of a character on a basis of $X_{p,{\rm fr}}$ to see surjectivity onto this dual. This proves the exact sequence.

Finally every nonzero integer acts invertibly on all but finitely many factors, so acts invertibly on $J_F$. If $\mathcal E$ has infinite order, a nontorsion unit has nonzero logarithm in every completion since the kernel on local units consists of roots of unity. Thus every $J_p$ has positive rank. Choose a nonzero vector at each prime and multiply the family by arbitrary binary sequences. Two resulting families agree in the quotient only when the sequences differ at finitely many places. This yields continuum cardinality, also an upper bound by finite generation of each factor. Over the countable field $\Q$ this implies the dimension assertion. For finite $\mathcal E$ the factors are zero outside finitely many primes.
\end{proof}

For example $F=\Q(\sqrt2)$ already gives this full dimension. Every element in this generic kernel vanishes under every fixed finite coefficient reduction by divisibility, and on all vertex maps on a common open by definition. Its only possible support in the mapping fibre is in the comparison paths. The calculation uses the retained integral gauge and the precise restriction maps. It is specific to the indicated limit of categories and warns against treating unrestricted derived maps there as automatically motivic. The same calculation for maps between two permutation objects uses the components of their product as above.

\begin{proposition}\label{maximal}
Let $L_F$ be the filtered colimit defining the generic mapping group. Then
\[
 (L_F)_{\rm div}=J_F
     =\ker\left(L_F\to\prod_p H^2_{\Et}(F,\Z_p)\right).
\]
The target uses actual derived inverse limits at the field. On each fixed open $L_S$ has zero divisible subgroup.
\end{proposition}

\begin{proof}
Fix $p$, put $W=T[1/p]$ and set $H(W)=H^2_{\Et}(W,\Z_p)$. We need two facts. First $H(W)$ injects into $H(\Spec F)$. Second the filtered union of the $H(W')$ over nonempty smaller opens $W'$ has no nonzero divisible subgroup. We include proofs because separate reduction at every finite exponent would give a weaker test.

Allow $j:W'\to W$ to be either such an open or the generic point, and put $\Lambda_n=\Z/p^n$. On $W$ let $D_{j,n}$ be the cone of
\[
 \Lambda_n\to Rj_*\Lambda_n.
\]
This cone starts in degree one. Indeed the stalk formula \cite[Tag 03Q7]{Stacks} applies, including to the affine generic inclusion. At a missing closed point $w$ we have the fraction field of a strictly henselian discrete valuation ring. It is connected, and its first cohomology is $\Lambda_n(-1)$ as a residue Galois module. To see this, use Kummer theory \cite[Tag 03PK]{Stacks} with $\mu_{p^n}$. Units admit the required roots by Hensel's lemma, leaving the valuation modulo $p^n$ with trivial action. Untwisting gives the assertion, compatibly under reduction.

Thus $H^1(W,D_{j,n})$ injects by its stalks into the product over missing $w$ of $\Lambda_n(-1)^{\Gal(\bar k_w/k_w)}$, where $k_w$ is the residue field. The limit of each factor is zero because arithmetic Frobenius acts by the inverse residue cardinality, different from one on the torsion-free limit. Consequently
\[
 H^1\left(\invlim_n\RG(W,D_{j,n})\right)=0 .
\]
There is no derived limit error from degree zero. The triangle gives the desired injectivity.

For an open $W'$ the cone is the finite sum of its parts on the missing closed points. This follows by the unit map to the sum of the closed direct images of its restrictions, checked on stalks. At each $w$ the part is independent of other deleted points by restriction to a neighbourhood. Equivalently use the same stalk formula and its natural map to the calculation for the generic point. The maps of cones for further deletion are inclusions of these summands, as is seen by restriction to each point. Write $C_w$ for the derived inverse limit of sections of one such part. Its $H^2$ injects into the product of the finite-level second cohomology groups by the inverse limit exact sequence, since first cohomology at each level is finite by the stalk calculation. In particular $H^2(C_w)$ has no divisible subgroup, as each level is killed by a power of $p$. Passing to the union embeds the quotient by $H(W)$ into $\bigoplus_w H^2(C_w)$. Also $H(W)$ itself injects into the product of its finite levels. Indeed $H^1(W,\Lambda_n)$ is finite by class field theory. The allowed ramification set is finite and the local unit groups modulo $p^n$-th powers are finite, so a single ray group suffices at each exponent. This proves the second fact.

Now projection from $L_F$ to each field group lands in that reduced union. Thus all divisible subgroups map to zero. If all field images vanish, take one open representing the arrow. By the first fact every completed column on this very open is zero on the arrow. The gauge projections vanish by the weight zero calculation and the filtered group vanishes by concentration in degree zero. For $V=\Z^{T(\C)}$ the Betti projection vanishes because $H^2(C_2,V)\to H^2(C_2,V\otimes\Z_2)$ is injective by Shapiro on permutation summands and the coefficient edge at two agrees with the column projection. This proves the kernel assertion. Apply Theorem~\ref{allkernel} for unique divisibility in the colimit. On a fixed open the kernel is instead a product of finitely generated $\Z_p$-modules, each with zero divisible subgroup.
\end{proof}

\subsection{An order thirteen example with a sharp prime test}
Take
\[
 S=\Spec\Z[1/26],\qquad F=\Q(\sqrt{2}),\quad
 T=\Spec\OO_F[1/26],\quad e=1+\sqrt{2},\qquad p=13.
\]
Write $\tau$ for the nonidentity field automorphism. The prime $p$ is inert. Use reciprocity with a fixed sign. At $\mathfrak p=p\OO_F$ use the unit functional
\[
 b(u)=\frac{\log u-\tau\log u}{2p\sqrt{2}}\in\Z_p .
\]
Its reduction modulo $p$ and zero on all other unit groups specify an order $p$ character $\lambda$, as proved below.

\begin{theorem}\label{pell}
The arrow $z(\lambda)$ has order $13$ and is not divisible by $13$ on this open. After deleting a finite set $D$ of other rational primes, it is divisible by $13^a$, $a\ge1$, if and only if for some $q\in D$ and $v\mid q$ in $F$,
\begin{equation}\label{prime}
 13^a\mid \#k_v^\times,\qquad e\bmod v\notin k_v^{\times 13}.
\end{equation}
At each fixed depth those rational primes have density $13^{-a}$. In the generic category the arrow has all these divisions separately and no compatible tower. It vanishes at every single finite coefficient level there, yet survives in the completed column.
\end{theorem}
\begin{proof}
The ring $\Z[\sqrt{2}]$ is norm Euclidean by rounding both coordinates, since the absolute norm of the error is at most $1/2$. Its units are generated by sign and $e$. Indeed for a positive unit between one and $e$, the absolute value of its conjugate is its reciprocal, so its $\sqrt{2}$ coefficient has absolute value less than $(e+1/e)/(2\sqrt{2})=1$, impossible. Use the ray class sequence and existence and reciprocity theorems of class field theory \cite[Ch.~V, \S\S1--3]{CFT}. Since the class number is one and $p$ odd, finite $p$-characters are specified by their local unit characters of finite support subject only to vanishing of the sum on global units.

The logarithm on principal units identifies them with $p\OO_{F_{\mathfrak p}}$ and kills the prime-to-$p$ roots, so $b$ is the surjective second coordinate on divided logarithms. We have $\tau e=-1/e$ and $e^{14}\equiv-1\bmod p$. The coefficient of $\sqrt{2}$ in $e^{14}$ is $80782=13^2\cdot478$. Since $e^{14}-e^{-14}$ is twice that coefficient times $\sqrt{2}$ and $e^{14}-1$ is a unit, $v_p(e^{14}+1)=2$. Thus $\log e$ is anti-invariant of valuation two, and $v_p(b(e))=1$. This proves existence and uniqueness of the stated character and gives conductor $\mathfrak p^2$. Its extension over $F$ is cyclic of degree thirteen. It is dihedral over $\Q$ by anti-invariance.

By Theorem~\ref{detect}, divisibility of $z(\lambda)$ by $p^a$ is equivalent to $p^a\mu=\lambda$ in $D_U$ on the open under consideration. Such a $\mu$ is killed by $p^{a+1}$, so via $1\mapsto 1/p^{a+1}$ it is precisely a lift to $\Z/p^{a+1}$ reducing to $\lambda$. Every lift at $\mathfrak p$ is a primitive linear functional on divided logarithms reducing to $b\bmod p$. Its conductor exponent is $a+2$. Since the divided logarithm of $e$ is divisible by $p$, its value there agrees with $b(e)$ modulo $p^2$ and has order $p^a$. At every other finite place the unit character takes values in $p\Z/p^{a+1}$ and factors through residue units by the pro-residue-characteristic kernel. The sum on $e$ forces at least one such value of full order $p^a$, equivalent to \eqref{prime} by cyclicity. No place above two helps. Conversely at any such $v$ one can prescribe exactly the negative of $b(e)$ using the cyclic residue units since $e$ generates their $p$-primary quotient. Take $b\bmod p^{a+1}$ at $\mathfrak p$ and zero at all other places. The ray condition holds. This proves the exact criterion by Theorem~\ref{detect}. It also produces divisions by diagrams of the same form \eqref{coverclass}. An additive $\Q_p$ lift would kill all unit groups away from $p$ by local reciprocity, contradicting the first division criterion. Thus even after arbitrary finite ramification is allowed at successive depths no compatible tower exists.

For the density put $m=p^a$, $K=F(\mu_m)$ and $L=K(e^{1/m})$. The product description
$\Gal(K/\Q)=\langle\tau\rangle\times(\Z/m)^\times$ follows by ramification at two. The cyclic Kummer group $C=\Gal(L/K)$ has order $m$. Indeed $e$ has no $p$th root in $F$ by the units calculation. A $p$th root in $K$ would give the real positive root in $K$ too, generating a nontrivial normal real extension of $F$ since $K/F$ is abelian. This is impossible since the polynomial has only one real root. Thus the Kummer class has order $m$, as $K$ contains all $m$th roots of unity. The relation $\tau e=-1/e$ makes $L/\Q$ Galois.

For split primes the test requires $q\equiv1\bmod m$. For inert primes it requires $q\equiv-1\bmod m$ by $e^{q+1}\equiv-1$ and the order of $e$ modulo $m$th powers. In either case the prime above $v$ in $K$ has the same residue field. Condition \eqref{prime} now says its Frobenius generates $C$, by the residue Kummer pairing. Over $(1,1)$ there are $\varphi(m)$ such elements. Over $(\tau,-1)$ both the class of $e$ and the roots of unity are inverted, so the coset centralizes $C$. For a lift $g$ the relevant Frobenii are the squares $(gc)^2=g^2c^2$ with $c\in C$, running over $C$ once since $m$ is odd. This gives another $\varphi(m)$ elements. The conditions are conjugacy invariant. Chebotarev \cite[Ch.~V, Thm.~3.23]{CFT} gives density $2\varphi(m)/(2m\varphi(m))=1/m$.

The generic class therefore has separate divisions of every depth. Its projection to the completed column survives by the proof of Theorem~\ref{detect}, since no continuous additive lift exists. Multiplication by a fixed finite modulus kills the corresponding coefficient category, while the class admits division by that modulus using the $p$-power case and its prime-to-$p$ torsion automorphisms. This proves the last assertion.
\end{proof}

The distinction between arbitrary cyclic embeddings and a $\Z_p$-extension belongs to the classical Bertrandias--Payan problem, see \cite[\S1.1]{BP} and \cite{Nguyen}. The assertion here is about all possible divisions in a particular category of arithmetic realizations, with an explicit finite diagram and the exact cost in deleted primes. The order thirteen argument uses finite \'etale descent, the comparison of the maps and one completed column. Thus the mechanism also works in other categories with these features. It gives no claim that a deep diagonal comparison is needed for this particular obstruction.

\section{Which public predicate is being compared?}\label{public}
One motivation for the question studied here is item 6 of Alp\"oge's announcement of 7 December 2026 \cite{Alp}. That item names a candidate. We do not infer a set of axioms or an implication to any other announced claim from that description. Scholze's public account \cite{MO} initially reports the intended direction after contact with Alp\"oge, with no knowledge of its mathematical content. The 14 December edit concerns the earlier Lean release. The 29 December edit points tentatively to a different public repository and leaves the relationship to Scholze's own lecture notes open. The repository README inspected for this comparison carries anonymous attribution. We therefore test a precise public statement without assigning it an author. The two guides commissioned by M.~Rubinstein \cite{Guides} are useful for locating the definitions. We select three uses of the word shtuka for comparison. See the overview, Section~4, and the proof guide, Table~1, Sections~11 and~22 and Appendix~A.3. The guide records other uses as well. We checked the declarations at the revision in \cite{GLN}. Its only file change from \texttt{2e2c0bfdd88e} is the addition of the README.

\subsection{Real jumps, barcodes and numerical functionals}

The condition \texttt{ShtukaCondition} of \cite{GLN}, in the shtuka clauses of \texttt{Results}, concerns decreasing filtrations $W_\mu^i$ of a fixed dual space of dimension $n$ over a characteristic zero field, indexed by a positive real scale $\mu$. They start at the whole space in degree zero and end at zero. The zero filtration here vanishes in positive degrees. For filtrations $A,B$ put
\[
 d_{ij}=\dim(A^i\cap B^j),\qquad
 m_{ij}=d_{ij}-d_{i+1,j}-d_{i,j+1}+d_{i+1,j+1}.
\]
The relative position lists $j-i$ with multiplicity $m_{ij}$. The real legs $a_i$ are strictly increasing. For every $s>1$ sufficiently close to one in a fixed dense multiplicative subgroup, the condition requires $W_{\mu/s}=W_\mu$ outside the intervals $(a_i,sa_i]$. Inside the $i$th it prescribes a relative position for $(W_{\mu/s},W_\mu)$ different from the all-zero list. It also requires compact support and constancy in some left neighborhood including each point. An adelic frame is used by nearby constructions, but is not an argument of this condition.

Here is an elementary way to delimit this test. It is equivalent, for the fixed dense subgroup, to a finite step function with exactly these jumps and positions, zero on the exterior intervals, constant on $(a_i,a_{i+1}]$. Indeed if $\mu<\nu$ are sufficiently close within the same band, choose $s$ just above $\nu/\mu$ in the subgroup so that $\nu/s$ is in the left neighborhood of $\mu$ and no leg is crossed. The equality outside the modification intervals gives $W_\nu=W_\mu$. For any pair in the band one can subdivide in a geometric progression with ratios below the single permitted dilation bound. Compact support gives the exterior values. For $s$ close enough, comparison across any cut now sees just the two neighboring values. The relative position of a filtration with itself consists of $n$ zeros by the dimension formula. Thus every specified jump is genuine. Conversely separate the finitely many cuts by taking $s$ smaller than every successive ratio, which verifies all comparisons. For no cuts the function is zero.

When $W_\mu^2=0$ the associated \texttt{IsBarcode} condition describes a unique multiset of intervals. For a direct proof let $V_i$ be the degree-one spaces on the consecutive bounded bands, with zero on the two exteriors. Put $V_{ij}=\bigcap_{i\le h\le j}V_h$. For each nonempty string of bounded bands $i,\ldots,j$ choose representatives of a basis of
\[
                 V_{ij}/(V_{i-1,j}+V_{i,j+1}).
\]
Give each representative the bar consisting of that string of bands. For any string $u,\ldots,w$, the representatives whose bars contain it span $V_{uw}$ by downward induction on the length. Their number is exactly $\dim V_{uw}$ by telescoping the second differences of $\dim V_{ij}$, since the two denominator terms intersect in $V_{i-1,j+1}$. Hence they are independent there. Every closed interval of real scales visits a consecutive string of bands, with the containing bars determined by the strict lower and weak upper endpoint tests. This proves the required span and independence conditions, and the same differences recover the multiplicities from any realization. Compare the interval decompositions of zigzag persistence \cite{Zigzag}.

These intervals alone forget how the lines sit in the ambient space. On four separated nonempty bands in a dual plane take the successive lines generated by
\[
             e_1,\quad e_2,\quad e_1+e_2,\quad e_1+\lambda e_2,
                   \qquad \lambda\ne0,1,
\]
and zero in every gap. All choices have the same four bars and the same jump types. A single linear change preserving the first three lines is scalar, so it cannot carry the fourth to a different choice. This example concerns forgetting to bar endpoints. The source retains the actual filtrations.

The separate structure \texttt{Grand.Shtukas} has a signed numerical functional of degree twice the field rank, tests against fixed chains with summable control, covariance under adelic changes with a determinant factor, and a further condition detecting an exceptional chain. The declaration \texttt{Grand.nonempty\_shtukas} assumes a field structure and field rank at least two. These are numerical conditions. Neither this declaration nor the barcode test is the representation assertion compared next.

\subsection{The representation assertion}
Fix the release in \cite{GLN}, using the challenge and solution declarations by name. The challenge statement \texttt{Results.shtukas\_definition} includes the assertion \texttt{AbelianMotives.Shtukas} and further crossing and nontriviality conditions. The solution assembles a base, systems, scaling, the representation assertion, a spanning statement under hypotheses, and positivity with additional conditions. In particular the proof of \texttt{theoremD} uses ambient structure including a heighted place system with its stipulated laws. We compare its target \texttt{RepresentationHasShtuka} for a fixed such system $W$. The following describes the data pertinent to the tests. For the complete asymptotic predicates use the named declarations in \cite{GLN}. The comparisons below concern the stated reading of this one predicate. They do not assert a formal identification of the library with the present category. Theorem~\ref{main} and the arithmetic arguments in Section~\ref{division} are independent of this reading.

The input is a nonzero finite dimensional continuous semisimple $\Q_\ell$-representation $\rho$ of the Galois group of a number field $K$, unramified off a finite set. There are parameters $C,\theta$ with $\theta\ge0$. Cofinitely in finite places $v$, for every lift of \emph{arithmetic} Frobenius the trace must be a rational integer bounded in absolute value by $C(\# k_v)^\theta$. This follows from \texttt{IsFrobeniusAt}, with the positive residue power, and \texttt{SmallTrace}. The $\Z_\ell$-module structure required on the rational space in the scalar tower does not specify a finite full lattice in it.

The existential output uses the order $O=\Z_\ell[\rho(G_K)]$ in the rational endomorphism algebra. It is the ordinary trace restricted to $O$ with values in $\Z_\ell$, together with a real family of boxes of flags on the additive quotients $O/\ell^n O$. For all permitted asymptotic indices and positive scales \texttt{ShtukaOf} imposes the low lattice and scaling conditions, fibre lattice tests and bounded transport in both directions by conjugation with powers of Frobenius. The prime tests also impose shortness of the matrices themselves, uniqueness up to the specified generic sameness against competing low lattices, and unit, multiplication and trace duality conditions. In particular conjugation alone would omit a hypothesis. \texttt{GoodPrime} requires a rational prime greater than three, unramified in the field and with trivial inertia action at every place above it. \texttt{FrobAt} tests compatibility with the system's actual lift, and \texttt{AtPrimes} uses its nearly-everywhere quantifier. The construction in the solution uses the representation in forming a particular witness. An existential witness, that chosen formula, and the labelled input together with any further markings are distinct objects of comparison.

\begin{proposition}\label{separate}
The direct substitution of untwisted contravariant cohomology into this predicate fails on two of Section~\ref{examples}'s tests. Even retaining the complete labelled rational action and order on admissible dual inputs does not determine the integral column of the original variety. This failure occurs at both coefficients two and three, detected at the good prime seven.
\end{proposition}
\begin{proof}
On the second cohomology of the projective line the trace in the required convention is $1/p$. On the first cohomology of $E_0$ it is $a_p/p$. For every $p\equiv1\bmod4$ the four rational two-torsion points give $a_p\equiv2\bmod4$, while $|a_p|\le2\sqrt p<p$. There are infinitely many such primes. Taking the inverse operator after the test does not rectify the input condition. The duals have integral arithmetic traces.

For the lattice assertion use rational Tate modules of elliptic curves. The first pair is
\[
 y^2=x^3-x,\qquad y^2=x^3+4x .
\]
The map $(x,y)\mapsto(x-1/x,y(1+1/x^2))$ satisfies the second equation by substitution. It is nonconstant and extends by properness, sending the origin to the origin, hence is an isogeny. At seven the fixed subgroups of two-torsion have orders four and two, since $-4$ is nonsquare. The common rational two-adic representation is already irreducible by Frobenius at five with discriminant $-16$, a nonsquare over $\Q_2$.

The second pair is
\[
 y^2+xy+y=x^3,\qquad y^2+xy+y=x^3-5x-8 .
\]
Their discriminants are $-26,-26^3$. With $Y=2y+x+1$ use
$X=x+1/x+1/x^2$, $Y'=Y(1-1/x^2-2/x^3)$.
Expanding gives $(Y')^2=4X^3+X^2-18X-31$. The same extension argument gives an isogeny. For $Y^2=f(x)$ at seven the nonzero three-torsion points are affine flexes with $Y\ne0$, hence satisfy $f'(x)^2=2f(x)f''(x)$ by the tangent expansion. For $f=4x^3+x^2+2x+1$ only $x=0$, $Y=\pm1$ qualify. For $f=4x^3+x^2-18x-31$ the list is $x=0,2,3$ with $Y=\pm2$ and $x=4$ with $Y=\pm1$. Thus the fixed orders are three and nine. The first curve has nine points at seven by direct counting, so the common rational three-adic representation is irreducible by Frobenius discriminant $-27$, of odd valuation.

The representations are continuous, unramified away from finitely many primes and meet the trace bound with $C=2,\theta=1/2$ by the elliptic Frobenius polynomial. Identify each rational pair by its isogeny on exactly the same space. This makes \emph{all} labelled rational operators identical, hence also the embedded order, ordinary trace, admissible prime tests and sets of possible witnesses with the same parameters. Yet the dimensions of the finite fixed spaces just computed differ. The same holds on duals since a matrix and its dual inverse have the same fixed dimension. These are actual reductions of the integral columns by Section~\ref{classical}. The argument is unconditional and requires neither existence nor uniqueness of a witness.
\end{proof}

\subsection{Forgetting the label}
There is a separate elementary invariance of the witness condition. Twist a qualifying input by a sign character unramified at every finite place of residue characteristic greater than three, for example the character of $\Q(i)/\Q$ over $\Q$. Fix $W,C,\theta$. The order and trace are unchanged, as are the good primes, the lifts tested there and conjugation by all powers. The sign change in the shortness test also preserves it. In \texttt{Vec} the residue maps out of the scalar boxes change from $f$ to $-f$. The graph shear $(x,y)\mapsto(x,y+f(x))$ changes to its inverse. The action on flags of a bijection preserves ranks and meets, hence the joint distribution defining distance, and commutes with reduction. Therefore the distances from a sum flag to its two images coincide. This works index by index even for varying signs and for every competitor in the uniqueness clause. The algebra tests are unchanged. Thus the sets of witnesses coincide. Already the trivial and indicated nontrivial sign representation have distinct labelled rational actions. This observation concerns the sets defined by the predicate, with no assertion of equality of a particular choice of outputs.

The distinguishing data in Proposition~\ref{separate} can be supplied separately by specifying the original Tate lattices. The larger library itself contains scheme-level definitions including \texttt{IntegralAdicCohomology} and integral operations. Our examples do not identify the values of the whole library on the two schemes. Conversely we have constructed no Gaussian height system with those laws from $\SL$. Neither an equivalence of the theories nor a comparison establishing superiority or priority follows.

Sutherland's report \cite{Suth} records six successful checks out of eight, including a comparator run with an allocator adjustment, and two without a verdict owing to export size. These checks concern the specified Lean challenge at commit \texttt{2e2c0bfdd88e}. We did not rebuild it, certify its imported proofs, or use challenge placeholders as mathematical proofs. The tests above compare quantifiers and prove separation results without importing any claimed consequence of that release.

\paragraph{The common Betti term.}
ULAM.AI \cite[Thm.~10.6]{UlamDec} gives a monoidal homotopy
pullback over a single integral Betti object. Its good-prime branches
retain Frobenius actions at finite coefficients away from the diagonal,
including paths of comparison on maps. Our lisse towers retain Galois
actions on the punctured opens. The filtered Rees object and the
diagonal gauge comparisons are further data. The proposed functor
here has smooth proper inputs. It does not establish existence in
the sense of \cite[Def.~7.3 and Problem~12.2]{UlamDec}, or identify a
value of the universal construction in its Theorem~10.2.
The kernel calculated in Section~\ref{division} detects the effect of
forgetting comparison paths. This alone gives no lower bound on the
number of distinct coefficient primes needed to distinguish objects.

\paragraph{Common lattices and simultaneous tests.}
A common integral lattice and compatible maps already occur in
Le Blanc's formal-disc theory \cite[Def.~4.2, Thm.~4.3 and \S\S23--24]{LeBI}.
The finite-support descent data there include local Wach modules and
commuting lifts of the other prime actions.
The related theory of arithmetic differentials \cite{LeBII} concerns
additional geometric data.
Duchet-Annez's finite graph problem \cite[\S\S4.5--4.7]{DAGraph}
exhibits a least simultaneous rational rank exceeding the pairwise requirements.
The invariant there is rank. The matched-bundle description
\cite[Thm.~1.1]{DATuple} also places local lattices and flags on
a common rational space with an integral group.
In particular the need to use one map at several primes
is already a linear phenomenon. These comparisons do not identify the
categories or transfer existence and descent theorems between them.

\section*{Contributions and AI use}

\phantomsection\label{aid}
\addcontentsline{toc}{section}{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex, principally GPT-6.3 Astra, developed the arithmetic diagram from an earlier construction, worked out the comparison maps, integral modification, period arguments and finite-cover examples, and drafted the paper. Separate Codex analyses tested base change and descent on maps and checked selected finite examples.\par
\smallskip\noindent Anthropic Claude Code contributed exploratory work. Google Gemini, including Neon, examined categorical and period comparisons. Some arguments in Sections 4 to 6 and 9 extend beyond earlier checks. The Lean work cited in Section 9 concerns a separate statement.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}